\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in,includefoot]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,pdftitle={Negative Answers to Six Questions in Ring Theory, Nonassociative Algebra, and Group Theory},pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Negative Answers to Six Questions]{Negative Answers to Six Questions in Ring Theory, Nonassociative Algebra, and Group Theory}
\author{}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{January 3, 2027}
\begin{document}
\begin{abstract}
We give negative answers to six questions in algebra recorded by 1982.
Conjugacy of finitely generated subalgebras under automorphisms of a free associative algebra over a prime field is undecidable; over a particular computable field this holds also for free Lie and absolutely free nonassociative algebras (Kukin).
Validity of quasiidentities in finite binary-Lie rings, in free associative algebras over all fields, and in free Lie algebras over all fields is undecidable (Bokut').
Over the rationals, the varieties generated by sufficiently large matrix algebras and the varieties defined by standard identities of sufficiently large degree do not have the Magnus property (Bokut').
Over every countable field there is no countably dimensional nil algebra having every countably dimensional nil algebra as a quotient (Ryabukhin).
Periodic subgroups of finite-dimensional general linear groups over division rings need not be locally finite (Suprunenko).
Finally, a regular ring all of whose factor rings are stably finite need not be unit-regular (Goodearl).
\end{abstract}
\maketitle
\vspace{-2em}
\begingroup\small\setcounter{tocdepth}{1}
\let\originaltocsection\tocsection
\def\tocsection#1#2#3{\originaltocsection{#1}{#2}{#3%
  \ifcsname tocproblem#2\endcsname\space(Problem \csname tocproblem#2\endcsname)\fi}}
\expandafter\def\csname tocproblem2\endcsname{2.62}
\expandafter\def\csname tocproblem3\endcsname{2.24}
\expandafter\def\csname tocproblem4\endcsname{2.25}
\expandafter\def\csname tocproblem5\endcsname{1.114(a)}
\expandafter\def\csname tocproblem6\endcsname{2.100}
\expandafter\def\csname tocproblem7\endcsname{2.36}
\tableofcontents\endgroup
\vspace{-1.7em}
\section{Introduction}
The questions considered in this paper are recorded in the first two parts of the \emph{Dniester Notebook} \cite{dn}. The first three editions appeared in 1969, 1976 and 1982; its fourth edition, published in 1993, reproduces the earlier parts and adds a third part. We use the numbering of that edition. The questions numbered 2.24 and 2.25 also occur in Bokut's list of algorithmic problems published in 1982 \cite[Sections~3 and 7]{b224Bokut}. For the other four questions, the date indicates that the problem was recorded by 1982, rather than a claim about the first occasion on which it was posed.

Three of the questions concern decision problems. Kukin's question asks for ambient conjugacy of finitely generated subalgebras of a free algebra, not merely their abstract isomorphism or the orbit of a single element. The free associative case can be approached through the subalgebra membership problem, which Umirbaev \cite{K262Umirbaev} proved undecidable for free associative algebras. Drensky and Yu \cite{K262DY} studied the related orbit problem for individual elements. There is a further distinction between free Lie algebras over ordinary effective fields and free Lie algebras over computable fields whose polynomial factorization is not effective.

Bokut' considered both the validity of quasiidentities and the Magnus property for varieties of algebras. A quasiidentity is an implication from a finite conjunction of equations to a single equation, universally quantified over its variables. Deciding validity in a class depends on the class of algebras, not just on the equality problem in one fixed algebra. For the Magnus property the word problem is taken in presentations relative to the specified variety. In particular, a single relation in a variety is imposed in addition to all identities of that variety. The matrix algebra and standard-identity questions are addressed by encoding a fixed undecidable presentation with one relative relation. The argument for finite binary-Lie rings builds on Slobodskoi's finite-group undecidability theorem \cite{b224Slob}; those for the two free-algebra problems use polynomial arithmetic in characteristic five \cite{b224Denef,b224PPV}. The construction of a single relative relator in the matrix and standard varieties uses Sapir's finitely presented PI-algebra \cite{D225Sapir1989}.

Ryabukhin's question concerns nil algebras, meaning algebras in which every element is nilpotent. It asks for a single at most countably dimensional algebra from which all countably dimensional nil algebras arise as quotients. The corresponding class of locally nilpotent algebras is more restrictive. In 1976 Ryabukhin proved a quotient-universality result for that class \cite{R1114Ryabukhin}, extending the study of locally nilpotent algebras following Golod's construction \cite{R1114Golod}. We construct a two-generator nil algebra avoiding the quotients of any given countably dimensional candidate over a countable field.

Suprunenko's question is the analogue, for matrices over division rings, of the local finiteness assertion for periodic linear groups over commutative fields. The construction uses a sequence of hyperbolic quotients approaching an infinite Burnside group, with a uniform bound on the denominators of von Neumann ranks of matrices over their complex group algebras. The classical Burnside approximations of Ivanov \cite{spIvanovICM,spIvanovERA} give the proper two-dimensional models needed to apply the assembly theorem of Mineyev and Yu \cite{spMineyevYu}. We reconstruct the rank-projection method of Bunina, Miasnikov and Muliarchyk \cite{spBMM} in the ambient hyperbolic group. The example is in characteristic zero.

Goodearl's question relates direct finiteness of all factor rings of a von Neumann regular ring to unit-regularity. A Fredholm index obstruction provides a way to distinguish direct finiteness from cancellation in regular rings. For the construction here it is necessary also to control the two-sided ideals so that direct finiteness survives passage to every factor ring. We arrange this using a direct limit with embeddings that mix two finite-rank operator ideals. Compare the examples of Bergman and Chuang--Lee \cite{D236GoodearlBook,D236ChuangLee} and the positive result for semiartinian rings of Baccella and Spinosa \cite{D236BS}.

\section[Conjugacy of subalgebras (D2.62)]{Conjugacy of finitely generated subalgebras}\label{sec:kukin262}

Two subalgebras of a $k$-algebra are \emph{conjugate} if an automorphism
of the ambient $k$-algebra carries one onto the other. The inputs in
Kukin's question are finite lists of generators, not specified maps
between the lists. His formulation, recorded by 1982
\cite[Part II, no.~62, p.~36]{dn}, refers to a free algebra
and, parenthetically, to a free Lie algebra. We distinguish the
associative, Lie and absolutely free interpretations.

\begin{theorem}\label{thm:kukin262}
For $k=\mathbb Q$ or $k=\mathbb F_p$, with $p$ any prime, and $n\ge2$,
conjugacy of finitely generated subalgebras of the free associative
$k$-algebra of rank $n$ is undecidable. This holds in the unital and
nonunital signatures, even for nested subalgebras whose generating
lists differ by the addition of one element.

There is a fixed computable field $K$ of characteristic zero over which
conjugacy is undecidable both for one-dimensional subalgebras of the
ordinary free Lie algebra of rank two and for one-generator subalgebras of
the absolutely free nonassociative algebra of rank two.
\end{theorem}

Drensky and Yu \cite{K262DY} decide equivalence of \emph{individual
elements} in the rank-two associative algebra over an algebraically closed
constructive field. On the Lie side, Yapt\i{} \"Ozkurt
\cite[Thm.~3.1]{K262Ozkurt} considers whether an element's orbit meets
a prescribed subalgebra. For a nonzero element and a one-dimensional
target, this amounts to conjugacy of lines. Solvability of the scalar equations used in that approach is not automatic over a computable field. The distinction relevant
here is the effective structure of the coefficient field: in the second
assertion of Theorem~\ref{thm:kukin262} field arithmetic and equality
are computable, whereas the solvability of quadratic equations in $K$ is not.

\subsection{The membership input}
We give the reduction behind the membership obstruction of Umirbaev
\cite[Thm.~1]{K262Umirbaev}, using the commutator construction of
Bahturin and Olshanskii \cite[Section~2.2, Lemma~2]{K262BO}. All associative
algebras in this subsection have identity.

Let $X$ be a finite alphabet, let $X^*$ be its free monoid, and impose
finitely many relations $l_i=r_i$ between words. There is no algorithm
which, from this finite data and two words, decides equality in the
presented monoid \cite{K262Post}. We recall the reduction to make
explicit why allowing the relations to be used in either direction
does not invalidate the simulation. Take a deterministic Turing
machine with tape alphabet $\Gamma$, blank symbol $\square$ and a
single halting state $h$. We may take the tape infinite in both
directions and all nonhalting transitions defined. Write a configuration
as $\ell u q a v r$: $\ell,r$ are distinct end markers, $q$ is the
state, $u,v\in\Gamma^*$, and $a\in\Gamma$ is under the head. The
unwritten tape is blank. All symbols for states and end markers are
distinct from tape symbols. Introduce the following word relations,
displaying the direction of computation. For a transition which writes
$b$, enters $q'$ and moves right, use
\[
  qa c\longrightarrow bq'c\quad(c\in\Gamma),\qquad
  qa r\longrightarrow bq'\square r.
\]
For a left move use
\[
  cqa\longrightarrow q'cb\quad(c\in\Gamma),\qquad
  \ell qa\longrightarrow \ell q'\square b .
\]
A stationary move gives $qa\longrightarrow q'b$. At state $h$ use
the rules
\[
 c h\longrightarrow h,\qquad
 \ell h a c\longrightarrow\ell h c,\qquad
 \ell h a r\longrightarrow \ell H r
 \qquad(a,c\in\Gamma),
\]
where $H$ is a new terminal symbol. Each rule in either direction, in
any context in which it is applicable to a configuration word, yields
a configuration word or the terminal word $\ell Hr$. Conversely, any
inverse rule applicable to $\ell Hr$ inserts a single scanned letter
at the halting state. In the displayed direction a nonterminal valid
word has exactly one successor: at $h$ first erase the left tape, then
erase all but the last scanned cell and enter the terminal word. If
$w\to w'$, then $w$ eventually reaches $\ell Hr$ if and only if $w'$
does. This predicate is therefore constant on the equivalence classes
of valid words generated by symmetric rewriting. The initial
configuration is equivalent to $\ell Hr$ precisely when the computation
halts. A decision procedure for monoid equality would decide the
halting problem. For the latter impossibility, a putative decider for
halting of a program on an input permits a program on input $e$ to
loop if program $e$ halts on $e$ and to halt otherwise; evaluation at
its own index is a contradiction.

Let $F=k\langle X\rangle$, and let $I$ be the two-sided ideal generated
by $d_i=l_i-r_i$. If $w,w'$ are equivalent, each elementary replacement
changes a word by a left and right multiple of some $\pm d_i$; hence
$w-w'\in I$. Conversely the map to the monoid algebra of the presented
monoid kills $I$. Distinct elements of that monoid are distinct basis
vectors over $k$, so $w-w'\in I$ implies that $w,w'$ are equivalent,
in every characteristic. Thus membership of $f$ in an ideal given by
a finite list $d_i$ is already undecidable for these word differences.

In $F'=k\langle X,z\rangle$ consider the subalgebra
\[
 S=k\langle X,\ [z,x]\ (x\in X),\ z d_i\ (\text{all }i)\rangle,
 \qquad [z,x]=zx-xz .
\]
For $f\in F$ we have $zf\in S$ precisely when $f\in I$. Indeed,
for words $a,b$ in $X$,
\[
 z a d_i b=[z,a]d_i b+a(z d_i)b\in S
\]
because $[z,a]$ expands by the Leibniz rule into products of letters
of $X$ and the indicated commutators, and $d_i\in F\subset S$.
For the converse, grade by the number of occurrences of $z$. All
listed generators have degree zero or one, so the degree-one piece
of $S$ is spanned by products with exactly one degree-one generator.
Under the homomorphism $F'\to F[Z]$ sending $z$ to a central
indeterminate $Z$ and fixing $F$, such products land in $ZI$:
commutators map to zero and $a(z d_i)b$ maps to $Za d_i b$.
If $zf\in S$ then $Zf\in ZI$, whence $f\in I$. This supplies
uniform membership instances in free associative algebras on finite
alphabets using only the coefficients $0,1,-1$.

\subsection{From membership to conjugacy}
Take any of the membership instances just obtained: a free associative
algebra $A$, a finitely generated unital subalgebra $S\subset A$, and an
element $f\in A$ to be tested. Adjoin two free letters $t,u$ to $A$,
and in this larger free algebra put
\[
 B=\langle S,t,u\rangle,\qquad C=\langle S,t,u,tfu\rangle .
\]
Here and in this paragraph generation is as a unital $k$-algebra.
If $f\in S$ then $B=C$. Suppose $f\notin S$. We shall see that $B$ and
$C$ are not even isomorphic as $k$-algebras.

For a unital algebra $P$, write $P\langle Y\rangle$ for its free
extension by the letters in $Y$. As a vector space it is the direct
sum, over strings $y_1\cdots y_s$ in $Y^*$, of
$P^{\otimes_k(s+1)}$. Write a simple tensor as
$p_0y_1p_1\cdots y_sp_s$; multiplication concatenates strings and
multiplies the two touching $P$-entries. These operations give an
associative algebra with identity. A homomorphism on $P$ and arbitrary
images for $Y$ extend uniquely by evaluating the displayed tensors,
which proves the free-extension description.

Choose a vector-space basis $E$ of $S$ containing $1$ and extend
$E\cup\{f\}$ to a basis of $A$. Substituting $z'\mapsto tfu$ in
$S\langle t,u,z'\rangle$ sends every basis tensor to a basis tensor in
$A\langle t,u\rangle$. The occurrences of $f$ among its slots mark
exactly the inserted blocks $t f u$; every other slot has an entry in
$E$. Two marked slots cannot share a letter since the right letter of
one is $u$ and the left letter of the other is $t$. Contracting these
blocks recovers the original string with all its $E$-entries. The map
is therefore injective. Its image is $C$, and the same normal form
without $z'$ identifies $B$ with $S\langle t,u\rangle$.

For a unital finitely generated $k$-algebra $P$ with a character, set
\[
 m(P)=\max_{\chi:P\to k}\dim_k\operatorname{Der}_k(P,k_\chi).
\]
Here $\chi$ ranges over unital $k$-algebra homomorphisms, and a
derivation in this notation is a linear map $D:P\to k$ satisfying
$D(ab)=\chi(a)D(b)+D(a)\chi(b)$. A derivation is prescribed by
its values on a generating list, so this maximum is finite and
attained. Characters exist on $S$ by restriction of evaluation at zero
on $A$. The number $m(P)$ is invariant under $k$-algebra isomorphism.
A character on $P\langle y_1,\ldots,y_j\rangle$ consists of a
character on $P$ and arbitrary scalar values on the $y_i$.
For each such extension, a derivation on $P$ extends with wholly
arbitrary values on these $j$ letters: the homomorphism
$a\mapsto\chi(a)+\epsilon D(a)$ to
$k[\epsilon]/(\epsilon^2)$ extends by assigning the prescribed value
and linear coefficient at each letter. Conversely every extension arises
uniquely in this fashion. Thus
$m(P\langle y_1,\ldots,y_j\rangle)=m(P)+j$.
We have $m(B)=m(S)+2$ and $m(C)=m(S)+3$, as required.

The output pair is effective; choosing vector-space bases and computing
$m(S)$ are not part of the reduction. To fix the ambient rank at two,
enumerate all letters of $A\langle t,u\rangle$ and send the $i$th
letter to $a^i b$ in $k\langle a,b\rangle$, $i\ge1$. Reading up to
successive occurrences of $b$ recovers the indices; hence distinct
words have distinct images, and the algebra map is injective. Equality
and abstract nonisomorphism both survive this coding and the inclusion
into any larger rank. The constructed pair is conjugate exactly when
$f\in S$.

For the nonunital signature take the augmentation ideal of the free
algebra, where the augmentation $\varepsilon$ kills every letter.
Replace each listed generator $s$ of $S$ by $s-\varepsilon(s)$, and
similarly put $f_0=f-\varepsilon(f)$. The nonunital algebra generated by
the adjusted list is $\ker(\varepsilon|_S)$: after constants are
removed, products of positive length in the adjusted generators span
the kernel. Form the two nonunital outputs from that list by adjoining
$t,u$, and also $t f_0 u$ for the second output. Their scalar
unitizations recover $B$ and $C$, since $tfu-t f_0u=\varepsilon(f)tu$.
When $f\in S$ the two outputs coincide. In the other case any
nonunital isomorphism would extend to one of their unitizations. The
word coding preserves augmentations. This proves the first assertion
of Theorem~\ref{thm:kukin262}.

\subsection{The field and the two rank-two constructions}
Fix an infinite computably enumerable but undecidable subset
$W\subset\mathbb N$, for instance the diagonal halting set (with
infinitely many indices for programs halting immediately).
List its elements without repetition as $w_1,w_2,\ldots$; to obtain
$w_j$ wait for the $j$th distinct enumeration output. Write $p_i$ for
the $i$th prime, numbering the primes from the same first index as
$\mathbb N$. In the real algebraic numbers set
\[
 K_s=\mathbb Q(\sqrt{p_{w_1}},\ldots,\sqrt{p_{w_s}}),\qquad
 K=\bigcup_{s\ge0}K_s.
\]
The products $e_J=\prod_{j\in J}\sqrt{p_{w_j}}$, for
$J\subseteq\{1,\ldots,s\}$, are a basis of $K_s$ and every choice of
signs for these $s$ square roots acts on $K_s$. Here is the induction
which proves both statements. They hold in $K_0=\mathbb Q$. At stage
$s$, if $\alpha^2$ is a nonzero rational number, every sign change
carries $\alpha$ to $\pm\alpha$. The $e_J$ have distinct sign
characters, so a simultaneous eigenvector such as $\alpha$ is a
rational multiple of one $e_J$. In particular a rational prime has a
square root in $K_s$ only if it is one of the displayed primes, by
parity of prime exponents in a rational square. Thus the next prime
gives a quadratic extension. Appending its square root doubles the
basis, each old sign action extends by fixing the new root, and the new
root can have its sign changed independently. This completes the
induction. In the union, $p_i$ is a square precisely for $i\in W$.

Encode an element by a finite list of its nonzero rational coefficients
at the $e_J$, with $J$ a finite subset of enumeration \emph{positions}.
Multiplication uses
\[
 e_J e_L=\left(\prod_{j\in J\cap L}p_{w_j}\right)e_{J\mathbin{\triangle}L}.
\]
Equality and addition are coefficientwise. A nonzero element lies in a
stage determined by its largest listed position, and its inverse is
found by solving the multiplication matrix at that stage over
$\mathbb Q$. Thus $K$ is computable, and the map $i\mapsto p_i\in K$
is computable.

In the free Lie algebra on $x,y$ over $K$ put $c=[x,y]$, $V=Kx+Ky$,
and $P(v,w)=[[c,v],w]$ for $v,w\in V$. Jacobi gives
$P(v,w)-P(w,v)=[c,[v,w]]=0$ since $[v,w]\in Kc$. The three elements
$P(x,x),P(x,y),P(y,y)$ have distinct bidegrees and are nonzero:
under evaluation in the free associative algebra with commutator
bracket their coefficients on $x^3y,x^2y^2,xy^3$ are $1,-1,1$,
respectively. Thus $vw\mapsto P(v,w)$ embeds $\operatorname{Sym}^2 V$
linearly into the degree-four component. For $g\in\mathrm{GL}(V)$
the image of $P(v,w)$ under linear substitution is
$\det(g)P(gv,gw)$.

For $s\in K^\times$ set $h_s=P(x,x)-sP(y,y)$. If an ambient Lie
automorphism carries $K h_1$ onto $K h_s$, then $h_1$ goes to
$\lambda h_s$ for some $\lambda\ne0$. Passing to the abelianization
gives an invertible linear part $g$. In degree four the substitution
agrees with $g$: using any term of degree at least two in a bracket
of four letters gives degree at least five. Under the embedding just
constructed we obtain, in the symmetric algebra,
\[
 \det(g)\big((gx)^2-(gy)^2\big)=\lambda(x^2-sy^2).
\]
The left side splits into two linear factors over $K$; hence $s$ is a
square, as is seen by setting $y=1$. Conversely, for $s=b^2$ the
automorphism $x\mapsto x,\ y\mapsto by$ sends $h_1$ to $b h_s$.
Conjugacy of the lines $K h_1$ and $K h_{p_i}$ thus decides whether
$i\in W$.

Finally, take $q_s=xx-syy$ in the absolutely free nonassociative
algebra on $x,y$. Its universal commutative associative quotient is
$K[x,y]$ in the unital signature; in the nonunital signature it is
the augmentation ideal, to which we adjoin $K$. An automorphism of
the free algebra induces an automorphism of this polynomial algebra,
since the relations imposing associativity and commutativity are
preserved also by its inverse. If the subalgebras generated by
$q_1,q_s$ are conjugate, the induced polynomial automorphism $\psi$
therefore satisfies
\[
 K[\psi(x^2-y^2)]=K[x^2-sy^2].
\]
Each displayed generator is a univariate polynomial in the other.
They are nonconstant, and the degrees of the two univariate polynomials
multiply to one: substitution into a nonconstant polynomial in $x,y$
defines an injective map from the univariate polynomial ring, by total
degree. Thus
$\psi(x^2-y^2)=\lambda(x^2-sy^2)+\mu$ for $\lambda\in K^\times$,
$\mu\in K$. But the left side is the product of $\psi(x-y)$ and
$\psi(x+y)$. Both factors are nonconstant and their degrees add to
two, so their leading forms split $x^2-sy^2$ into linear factors.
Again $s$ is a square, and scaling $y$ proves the converse already in
the free nonassociative algebra. Taking $s=p_i$ proves the last
assertion of Theorem~\ref{thm:kukin262}.

\section[Quasiidentities (D2.24)]{Quasiidentities of finite binary Lie rings and free algebras}
\label{sec:224}
A \emph{quasiidentity} is the universal closure of
\[
 (t_1=s_1\ \land\cdots\land\ t_h=s_h)\ \Longrightarrow\ t=s .
\]
All symbols are ring operations and zero; in the Lie case multiplication denotes the bracket. No coefficient or basis element is named. The decision problem asks for truth throughout a class, not equality in a given finite ring. Bokut' distinguished this problem from solvability of equations with coefficients in his 1982 survey \cite[Sections 7--8]{b224Bokut}. Of the six cases subsequently numbered D2.24, the finite Lie, alternative and Jordan cases had negative answers; see \cite{b224Popov,b224VP} and the references therein. Vazhenin classified critical fragments for noncyclic free Lie rings over the integers and for the variety of all Lie rings \cite{b224V89}. The investigations in \cite{b224KM1,b224KM2} consider equations with coefficients. The characteristic-zero free Lie construction in \cite[Section 3]{b224Seven} will be used in positive characteristic below.
\begin{theorem}\label{th:224}
The quasiidentity theory of each of the following classes is undecidable:
\begin{enumerate}
\item[(d)] finite binary Lie rings;
\item[(e)] free associative algebras over fields;
\item[(f)] free Lie algebras over fields.
\end{enumerate}
In (e) one may take either the unital free algebra or its augmentation ideal. In (e) and (f) the assertions refer to validity over all fields; they also hold for each fixed field of characteristic five and each fixed rank at least two.
\end{theorem}

\subsection{Finite binary Lie rings}
In a binary Lie ring each two elements generate a Lie ring. This two-generator characterization agrees in odd characteristic with the usual identities by Gainov's theorem \cite{b224Gainov}; only odd-prime torsion will be used.

Given a finite group presentation $G$ and a word $w$, it is undecidable whether $w$ survives in a finite quotient. Indeed, Slobodskoi proved that the universal theory of finite groups is undecidable \cite{b224Slob}. A conjunctive-normal-form clause in a universal group sentence is an implication from relators to a disjunction of equations $w_j=1$. If each $w_j$ survives in a finite image of the presented group, the direct product of the images witnesses their simultaneous survival. The converse is immediate. A clause with empty conclusion already fails in the trivial group. Thus a decision procedure for single-word survival would decide every clause.

For any prime $p$ put $k=\mathbb F_p$, $A=k[G]$ and $a=w-1$. From the group presentation one obtains a finite associative presentation of $A$ by adjoining a formal inverse $h_i$ of each generator $g_i$, with $h_i g_i=g_i h_i=1$ and the group relators. The element $a$ survives in a finite associative quotient if and only if $w$ survives in a finite group: a finite quotient group $Q$ gives $k[Q]$, while the images of the $g_i$ in a nonzero finite quotient of $A$ lie in its finite unit group.

For a unital associative $k$-algebra $B$ and $n=5$, define a Lie algebra on symbols $X_{ij}(b)$, $1\le i\ne j\le5$, linear in $b\in B$, with relations
\[
 [X_{ij}(b),X_{jk}(c)]=X_{ik}(bc)\quad(i,j,k\text{ distinct}),\qquad
 [X_{ij}(b),X_{rs}(c)]=0\quad (j\ne r,\ i\ne s).
\]
We need an effective finite presentation for this Steinberg Lie algebra when $B$ is finitely presented. We give the word-length argument (compare \cite{b224Steinberg}). For $B=k\langle Z\rangle$ with finite $Z$, take symbols for words of length at most one, including the empty word. Impose the first relation for total length at most one and the second whenever each length is at most one. Suppose symbols of length through $N\ge1$ have been defined, the first relation holds through total length $N$, and the second holds through total length $N+1$ with both lengths at most $N$. Set
\[
 X_{ij}(zv)=[X_{ih}(z),X_{hj}(v)]\qquad
 (z\in Z,\ |v|=N,\ h\ne i,j).
\]
For another admissible $h'\ne h$, insert $X_{hj}(v)=[X_{hh'}(1),X_{h'j}(v)]$. The Jacobi identity changes the bracket to $[X_{ih'}(z),X_{h'j}(v)]$, since $[X_{ih}(z),X_{h'j}(v)]=0$ by the induction hypothesis. This proves independence of $h$.

For a product of total length $N+1$ in the first relation, the case of first length one and second positive is the definition. If the first factor is $zv$ of length at least two, split it as above with an index distinct from the three endpoints. In the Jacobi expansion only the bracket of $X_{hj}(v)$ with the second factor $X_{jk}(u)$ survives. It is $X_{hk}(vu)$ by the first relation through degree $N$, and the exterior bracket gives $X_{ik}(zvu)$ by definition. This includes $u=1$. For an empty first word and a right word $zv$, split the right symbol; the bracket of the empty-word root with the letter root is the letter root on the composed edge, and the bracket of that same empty-word root with the tail root vanishes by mismatched endpoints. This proves the first relation through total length $N+1$. For the second relation of total length at most $N+2$, each word length at most $N+1$, the only new cases have a word of length at least two. Split a longest word, first letter and tail, using an index outside all four endpoints. Both brackets with the other symbol vanish by the preceding induction hypothesis: each component length is at most $N$ and each total is at most $N+1$. Jacobi gives zero. This proves the induction. The constructed symbols satisfy the entire defining presentation and the original short symbols map identically in either direction. For $B=k\langle Z\rangle/(r_1,\ldots,r_m)$ add the finitely many relations $X_{ij}(r_h)=0$. The chain-root relation kills $X_{ij}(u r_h v)$ for arbitrary words $u,v$, first multiplying on one side and then on the other. Hence these extra relations impose precisely the two-sided coefficient ideal.

A homomorphism from this Lie algebra over $A$ into a finite $k$-Lie algebra that does not kill $X_{12}(a)$ exists precisely when $a$ survives in a finite associative quotient. In one direction send roots to elementary matrices $E_{ij}(\bar b)$ over that quotient. In the other let $I$ be the kernel of the coefficient map $b\mapsto\overline{X_{12}(b)}$. Bracketing with unit roots changes either endpoint to any available third index, without changing the coefficient. All ordered pairs of distinct indices are connected by these moves (one can first move a conflicting endpoint to a spare index). Thus all coefficient kernels coincide. The chain relation gives $AI+IA\subseteq I$, and $A/I$ embeds additively in the finite target with $\bar a\ne0$.

To pass to binary Lie rings we express the entire finite root-generator tuple by two Lie terms in a finite matrix witness. Let $a_1,\ldots,a_m$ be the associative generators including inverse symbols, $N=6+2m$, and choose a prime $p>2^{N+1}$. Label matrix positions by core indices $1,\ldots,5$, a hub $h=6$, and disjoint pairs $(u_j,v_j)$ for the $a_j$. For a finite image $B$ over $k=\mathbb F_p$, write $b_j$ for the images of the generators and use the matrices
\[
 D=\operatorname{diag}(1,2,\ldots,2^{N-1}),\qquad
 Y=\sum_{i\ne h}(E_{ih}(1)+E_{hi}(1))+
       \sum_{j=1}^m E_{u_jv_j}(b_j).
\]
Here the $i$th diagonal entry of $D$ is $2^{i-1}1_B$. All nonzero directed differences $\lambda_{ij}=2^{i-1}-2^{j-1}$ are distinct modulo $p$: over the integers their sign, $2$-adic valuation and odd part recover both indices; their range has width less than $p$. If $S$ is the finite set of cells specified in $Y$, the term
\[
 \left(\prod_{(r,s)\in S\setminus\{(i,j)\}}
 \frac{\operatorname{ad}D-\lambda_{rs}}{\lambda_{ij}-\lambda_{rs}}\right)Y
\]
extracts the $(i,j)$ component for $(i,j)\in S$; on a cell the operator $\operatorname{ad}D=[D,-]$ acts by its difference. The scalar coefficients reduce to integer multiples, so this is indeed a two-variable term. Bracketing the two unit edges through $h$ gives $E_{ij}(1)$ for distinct nonhub indices. The brackets of $E_{i u_r}(1),E_{u_rv_r}(b_r),E_{v_rj}(1)$ along the path give $E_{ij}(b_r)$ for distinct core $i,j$. Thus we have terms for every short root generator.

Substitute these terms into the finite Lie relators and the term $X_{12}(a)$. The antecedent is the vanishing of the resulting relators together with $pD=pY=0$, the consequent the vanishing of the resulting marked term. In any finite binary Lie witness to failure, the two entries generate an ordinary Lie ring killed by $p$ by bilinearity. The evaluated generator terms consequently give a homomorphism into a finite $k$-Lie algebra preserving the nonzero marker. Conversely, a finite quotient $Q$ in which $w$ survives gives the displayed pair over $k[Q]$ in a finite ordinary matrix Lie ring, with nonzero marked term. This effective equivalence proves (d).

\subsection{Uniform arithmetic in characteristic five}
We give the arithmetic step for (e) and (f) with its uniformity in the chosen parameter. Let $F$ be any field of characteristic five and let $a$ be a nonconstant element of $F[T]$. Let $C$ be any commutative subring with
$\mathbb F_5[a]\subseteq C\subseteq F[T]$. We shall reduce integer Diophantine solvability to finite disjunctions of systems of equations in $C$ with the single named parameter $a$. This is the polynomial Pell method of Denef \cite{b224Denef} and the signed-power arithmetic of Pasten, Pheidas and Vidaux \cite[Section 4.3]{b224PPV}; we need soundness for arbitrary nonconstant $a$ and witnesses already in $\mathbb F_5[a]$.

Put $w^2=a^2-1$ and $z=a+w$, so $z^{-1}=a-w$. The polynomial $a^2-1$ is not a square, since $(a+Y)(a-Y)=1$ would imply $a$ constant. Clearing a relatively prime denominator excludes a square in $F(T)$ as well. In the resulting quadratic extension the norm-one elements with coordinates in $F[T]$ are exactly $\pm z^n$ for $n\in\mathbb Z$. Indeed, if $X^2-(a^2-1)Y^2=1$ and $Y\ne0$, then $\deg X=\deg a+\deg Y$. Replace $X$ by $-X$ if required to match the leading coefficient of $aY$; this operation on norm-one elements is negative inversion. Multiplication by $z^{-1}$ changes the second coordinate to $aY-X$. Since
\[
 (aY-X)(aY+X)=Y^2-1,
\]
the new second coordinate vanishes or has smaller degree than $Y$. Descent ends at $\pm1$. Writing $z^n=X_n+wY_n$, multiplication adds indices, and inversion negates $Y_n$. For $n>0$, $\deg X_n=n\deg a$, $\deg Y_n=(n-1)\deg a$, since the Chebyshev recurrences have leading coefficient $2^{n-1}$. Also $X_{-n}=X_n$, $Y_{-n}=-Y_n$. In particular the exponents are unique. Select precisely $z^{\mathbb Z}$ by requiring a square of a norm-one element or $z$ times such a square. Multiplication in coordinates is
\[
 (X,Y)(U,V)=(XU+(a^2-1)YV,\ XV+YU).
\]
This interprets $0,1,+,-$ on integers via $(1,0),(a,1)$, pair multiplication and conjugation, respectively.

Divisibility $n\mid m$ is equivalent to $Y_n\mid Y_m$. For positive $n$, modulo $Y_n$ one has $Y_{n+j}\equiv X_nY_j$ with $X_n^2\equiv1$; reduction to the remainder of $|m|$ modulo $n$ proves the assertion by degree. Signs and zero indices follow from $Y_0=0$ and the preceding degree formulas. Write $n\mid_5 m$ for $m=\pm5^s n$ with $s\ge0$. This relation is expressed by existence of $R,S$ with
\[
 X_m^2-(X_n^2-1)R^2=1,\qquad
 (X_m+1)^2-\bigl((X_n+1)^2-1\bigr)S^2=1 .
\]
For $mn\ne0$ apply the Pell classification with the nonconstant parameters $X_n$ and $X_n+1$. Write $T_j$ for the first-coordinate Chebyshev polynomial, so $X_n=T_{|n|}(a)$. Degrees in both equations give the same positive index $r=|m|/|n|$. The signs in $X_m=\pm T_r(X_n)$ and $X_m+1=\pm T_r(X_n+1)$ are positive: the first follows from $T_r\circ T_{|n|}=T_{|m|}$, the second by leading coefficients. The composition rule follows by substituting $(v+v^{-1})/2$, whose image under $T_j$ is $(v^j+v^{-j})/2$. Thus $T_r(X+1)-T_r(X)=1$ as a polynomial identity. Write $r=5^s q$, $5\nmid q$. The same substitution and Frobenius give $T_r=T_q^{\,5^s}$. Since the difference for $T_q$ has degree $q-1$ and leading coefficient $q2^{q-1}$, we have $q=1$. Conversely $T_{5^s}(X)=X^{5^s}$ and the usual Pell pairs at the two parameters supply $R,S$. For $n=0$ the first equation forces $m=0$; at $n=m=0$ take $R=0,S=1$. For $m=0$, $n\ne0$ the second equation would have constant first coordinate $2\notin\{1,-1\}$, which is impossible.

For completeness, we express multiplication in $(\mathbb Z;0,1,+,-,\mid,\mid_5)$ by a positive existential formula. Write $P$ for the signed powers of five specified by $1\mid_5 x$ and $P_+$ for those divisible by five, specified by $5\mid_5 x$. For $m,n\in P_+$,
\[
 n=m^2\quad\Longleftrightarrow\quad (m-1)\mid_5(n-m).
\]
Indeed write $m=\epsilon5^r,n=\delta5^s$, $r,s\ge1$. Then
$n-m=\lambda5^h(m-1)$ for signs $\epsilon,\delta,\lambda$. If $s=r$, the left side is zero or has valuation $r$ and absolute value $2\cdot5^r$, both impossible. If $s>r$, $h=r$ and reduction after division by $5^r$ gives $\epsilon=\lambda$ modulo 5, hence as signs; then $s=2r,\delta=1$. If $s<r$, $h=s$ and similarly $\delta=-\lambda$, leaving $5^{r-s}=-\lambda5^r$, impossible. The converse follows from $n-m=m(m-1)$. Adding $m=\pm1,n=1$ defines squares on $P$.

The predicate $\exists b\in P_+:m\mid b-1$ picks out exactly the integers coprime to five, by taking a positive power of five congruent to one modulo $|m|$. For such $m,n$ the equation $n=m^2$ holds precisely when some $b\in P_+$ satisfies
\[
 m\mid b^2-1,\qquad n\mid b^2-1,\qquad b^8-m\mid b^{16}-n .
\]
The displayed powers use the already defined squares on $P$. Necessity follows by choosing $b\equiv1\pmod{|mn|}$. Conversely $|m|,|n|<b^2$, and $b^8-m$ divides $m^2-n$ while its absolute value exceeds $b^4+b^2$. Hence $m^2=n$. For $u$ coprime to five and $b\in P_+$, $u+b$ is again coprime to five, so $2ub=(u+b)^2-u^2-b^2$ defines their product. Include $b=\pm1$ separately. Every nonzero integer is $ub$ with $u$ coprime to five and $b\in P$; the preceding predicate for products and the two square predicates now compute $(ub)^2=u^2b^2$. Adding the zero case gives all squares, thus all multiplication by polarization. This uses finite disjunctions and existential equations or the two interpreted divisibility predicates, never an extra inequation. Integer Diophantine solvability is undecidable by the Davis--Putnam--Robinson--Matiyasevich theorem \cite{b224MRDP} (pass between nonnegative and signed integers by four squares).

All formulas just constructed are sound in $C$, by its embedding in $F[T]$. For a true arithmetic instance they have witnesses in $\mathbb F_5[a]$: apply the same construction already in this polynomial ring. In particular every divisibility witness in a true Pell divisibility test is a polynomial quotient there. The equivalence is therefore valid for every intermediate $C$ above.

\subsection{The associative interpretation}
Let $A=K\langle X\rangle$ be unital and $A^+$ its augmentation ideal, the span of nonempty words. We first prove the part of the polynomial centralizer theorem \cite{b224Bergman} needed here. For a nonconstant $a\in A$ on a finite ordered alphabet, $C_A(a)$ admits a $K$-algebra embedding in $K[T]$ under which $a$ is nonconstant.

Take the largest degree-lex word of a nonzero polynomial. The leading word of any nonscalar polynomial commuting with $a$ commutes with the leading word of $a$. Commuting nonempty words are powers of one primitive word: when lengths differ, remove the shorter word as a common prefix and use induction on total length. Hence in each degree at most one word can be a leading word of a centralizing element. Set $d=\deg a$. In each residue class of degrees modulo $d$ that occurs choose a centralizing polynomial $c_i$ of smallest degree (take $1$ in class zero). From any $f\in C_A(a)$ subtract a scalar multiple of $c_i a^j$ matching the leading word, where $\deg f=\deg c_i+jd$. The degree falls: any other term now leading in the old degree would violate uniqueness. This proves $C_A(a)=\sum_i K[a]c_i$; here $K[a]$ is central.

For a word $v$ let $\nu(v)$ denote the real number in $(0,1)$ with recurring base-$b$ digits $vvv\cdots$, assigning the alphabet distinct digits in $\{1,\ldots,b-2\}$. If $V$ is the integer with digit string $v$, then $\nu(v)=V/(b^{|v|}-1)$. Thus $\nu(uv)$ is the weighted average of $\nu(u),\nu(v)$, with positive weights proportional to $(b^{|u|}-1)b^{|v|}$ and $b^{|v|}-1$. Let $\mu$ be the largest value of a nonempty word occurring in $a$ or one of the $c_i$. Words of value at most $\mu$, together with the empty word, span a subalgebra, in which words of value strictly less than $\mu$ span a two-sided ideal (only nonempty words enter that ideal). Words of value $\mu$ are precisely positive powers of one primitive word. Indeed equality of the recurring strings implies that concatenating their two finite periods in either order gives the same prefix of length equal to the sum of the periods; the commuting-words argument applies. Consequently the quotient is a polynomial algebra $K[T]$. Its restriction $\phi$ to $C_A(a)$ has nonconstant image, since some nonzero coefficient of maximal periodic value survives, and distinct surviving words map to distinct powers.

The localization $K(a)\otimes_{K[a]} C_A(a)$ is a domain finite dimensional over $K(a)$, hence a division ring. Every nonzero element of $C_A(a)$ therefore divides a nonzero polynomial in $a$ in $C_A(a)$, by clearing central denominators in its inverse. A nonzero kernel of $\phi$ would make $\phi(a)$ algebraic over $K$, hence scalar. Module finiteness would then make $\phi(C_A(a))$ finite dimensional over $K$, contrary to its containing a nonconstant polynomial. Thus $\phi$ is injective. Since $a$ is transcendental over $K$ by degree, $\phi(a)$ is nonconstant. Commutativity of the centralizer follows as well.

In either the unital or augmentation-ideal language choose a frame $a=[u,v]=uv-vu$, $5a=0$, with the single inequation $a\ne0$. In characteristic five a pair of distinct free letters provides it. Conversely any such frame has characteristic five and $a$ has zero augmentation. Use as representatives the elements satisfying
\[
 \bigvee_{i=0}^{4}\ \exists s\quad (as=sa\ \land\ x=as+ia).
\]
In the unital case these representatives are $aC_A(a)$; in the nonunital case they are $aC'$, where $C'=\mathbb F_5+(C_A(a)\cap A^+)$. The latter is a subring containing $\mathbb F_5[a]$. In either case the represented multiplication of $x,y$ has representative $z$ exactly when $xy=az$: cancel $a^2$ in the domain. Addition and equality are ordinary addition and equality; the represented zero, one and parameter have representatives $0,a,a^2$. By the embedding just proved, the arithmetic construction applies. For an infinite alphabet take the finite set of letters appearing in a proposed tuple and all its witnesses; the centralizer argument for that finite alphabet gives soundness, and true instances have witnesses in $\mathbb F_5[a]$.

\subsection{The Lie interpretation}
Here $L$ is the ordinary free Lie algebra over a field $K$ of characteristic five, inside its enveloping algebra $T=K\langle X\rangle$. We give the frame argument of \cite[Section 3]{b224Seven} with the coefficients needed in this characteristic. Order the alphabet and take as leading word the lexicographically least word of maximal length. We use the Lyndon basis theorem \cite{b224Reut}: a nonzero Lie polynomial has Lyndon leading word, and the standard bracketing of a Lyndon word has that leading word with coefficient one. Here a Lyndon word is strictly smaller than its nontrivial proper suffixes; it is primitive and unbordered. For Lyndon words $P<Q$, $PQ$ is Lyndon and $P<PQ<Q$, $PQ<QP$. These integer triangular formulas hold over every field.

Given $[u,v]\ne0$ put $U=u$, $V=[u,v]$, $D=[U,V]$, and
\[
 P=[[D,U],[D,V]],\qquad Q=[[[D,U],V],D].
\]
If $u$ and $v$ have the same leading word, subtract a scalar multiple of $u$ from $v$ to cancel it in computing their unchanged bracket. The resulting nonzero distinct leading Lyndon words do not commute as words. Therefore $\deg V>\deg U$, so $U,V$ have distinct leading words. Denote the smaller by $X_0$ and the larger by $Y_0$; in the following list abbreviate them to $x,y$. When $U$ leads with $x$, the leaders of $D,[D,U],[D,V],[[D,U],V]$ are $xy,xxy,xyy,xxyy$. Thus the leaders of $P,Q$ are respectively
\[
 p=xxyxyy,\qquad q=xxyyxy .
\]
The comparison follows by the Lyndon concatenation inequalities, in particular $xy<yx$ in comparing the equal-length tails. Interchanging $U,V$ changes only the sign of $P$ and leaves $Q$ unchanged: $[[D,U],V]-[[D,V],U]=[D,[U,V]]=0$. The conclusions hold in either order. These distinct Lyndon words $p<q$ have a common length $\ell$.

On an auxiliary alphabet $\xi<\eta$ take the standard bracketings of the three Lyndon words
\[
 \xi\xi\xi\eta\xi\xi\eta,\qquad
 \xi\xi\xi\eta\xi\eta\eta,\qquad
 \xi\xi\xi\eta\eta\xi\eta ,
\]
each having its only run of three $\xi$'s at the beginning. Call their evaluations at $P,Q$ respectively $a,b,c$. Their leaders are the three indicated concatenations of $p,q$: equal block lengths preserve the lexicographic order of distinct block strings, so the leading coefficient survives substitution. The three resulting words are of equal length and, being leaders of Lie elements, are Lyndon. No nonempty proper suffix of any one is a prefix of any one of the three. For an overlap of length at most $3\ell$, all three prefixes coincide, so such an overlap would border the source word. For a longer overlap, an occurrence of $p^3$ starts strictly inside the source word. A full aligned block inside this occurrence is a cyclic rotation of $p$, hence cannot equal $q$, a distinct Lyndon word. Equality to $p$ forces block alignment by primitivity; this would give a noninitial run of three $\xi$'s.

Put $S=K\langle a,b,c\rangle$, $H=\operatorname{Lie}_K(a,b,c)$. They are free on these letters by distinct leading concatenations. The Poincar\'e--Birkhoff--Witt theorem, extending a basis of $H$ to a basis of $L$, gives $S\cap L=H$. As an $S$-bimodule $T$ is the direct sum of $S$ and the free bimodules $SmS$ over nonempty native words $m$ neither beginning nor ending in any of the three leading blocks. To see this, remove the maximal initial and final sequences of whole blocks from any word. Unless the word is entirely a concatenation, the sequences are disjoint by nonoverlap and leave a unique nonempty middle. Replace the removed blocks by their corresponding actual polynomials. The resulting products are triangular, with distinct leading words exhausting all words; in each bounded degree only finitely many words in any given finite alphabet occur. Restriction to the letters of the data suffices if the ambient alphabet is infinite.

If $[x,s]=[y,t]$ for distinct letters $s,t\in\{a,b,c\}$, then $x,y\in S$. Indeed, on any of the free bimodule summands, take a shortest left word appearing with a nonzero coefficient on either side's input. Left multiplication by $s,t$ contributes nothing to that length. Its right coefficients consequently obey $X s=Y t$, forcing both to vanish by their distinct final letters. Likewise $[x,s]\in S$ implies $x\in S$. The same two arguments hold for any subalphabet inside the free algebra $S$, now with single-letter leading blocks. For Lie inputs the resulting membership statements pass to the corresponding Lie subalgebra by PBW.

Define $\partial z=[z,a]$, $b_j=\partial^j b$, $c_j=\partial^j c$. Consider the existential conditions on $(x,y)$
\[
 [x,b]=[r,a],\qquad [y,c]=[s,a],\qquad [x,c]+[y,b]=[h,a].
\]
The first two equations descend to $H$, and then to the subalphabets $(a,b)$ and $(a,c)$, so $x\in\operatorname{Lie}(a,b)$, $y\in\operatorname{Lie}(a,c)$. The third implies $h\in H$. In degree $k\ge2$ in the letter $b$, the third equation gives $[x^{(k)},c]=[h^{(k)},a]$ because $[y,b]$ has $b$-degree one. Descent to $(a,c)$ forces $x^{(k)}=0$. The symmetric argument bounds the $c$-degree of $y$ by one. A Lie monomial in $a,b$ containing exactly one $b$ is zero or, up to sign, an iterated $\partial^j b$ (any nonzero all-$a$ branch of a bracket tree must be a single letter). Hence $x=\alpha a+\sum_j f_j b_j$ and $y=\beta a+\sum_j g_j c_j$.

Modulo the vector space $\partial H$ one has $[\partial z,t]\equiv-[z,\partial t]$ by the derivation rule. It follows that $[b_{2i},b]\equiv-[b_{2i},b]\equiv0$ since $2$ is invertible; the same holds with $c$. For the odd terms pass to $S/[S,a]$. The quotient identifies precisely words differing by moving an initial $a$ to the end, with basis given by the corresponding classes: move every initial $a$ to the end, leaving each all-$a$ word fixed. The expansion
\[
 b_j=\sum_{k=0}^j(-1)^k\binom jk a^k b a^{j-k}
\]
shows that, for $j>0$, the class of $ba^jb$ in $[b_j,b]$ has coefficient $1-(-1)^j$. Only the end terms of the two products contribute. Distinct $j$ have distinct degrees. Thus the first two conditions force $f_j=g_j=0$ for odd $j$. In $[b_j,c]$ the class of $ba^jc$ has coefficient one for every $j$, so the $[b_j,c]$ are independent modulo $\partial H$. For even $j$, $[c_j,b]\equiv-[b_j,c]$ by transfer. The third condition gives $f_{2i}=g_{2i}$ for each $i$; conversely these conditions on the coefficients put all three left sides in $\partial H$, supplying the witnesses $r,s,h$.

The pair represents $\sum_i f_{2i}t^i\in K[t]$, and every polynomial occurs. Equality of pairs is tested by $\partial(x-x')=0$ since the $b_{2i+1}$ are nonzero and of distinct degrees. Addition is given on representatives by addition of pairs, and $0,1,t$ have representatives $(0,0),(b,c),(b_2,c_2)$. Multiplication of two represented polynomials, with product represented by the third pair, is equivalent to
\[
 \exists z\quad [x_1,y_2]-[x_3,c]=[z,a].
\]
Indeed such a $z$ must belong to $H$ by descent. Transfer gives $[b_{2i},c_{2j}]\equiv[b_{2i+2j},c]$, while all terms involving an $a$ component vanish modulo $\partial H$. Independence of these classes says precisely that the coefficient sequence of the third polynomial is the convolution of the first two. The converse again follows from the same congruences. All the interpretation formulas use only existential equations in the language of Lie rings.

\subsection{From arithmetic to quasiidentities}
In the associative case require $a=[u,v]$, $5a=0$ and $a\ne0$; in the Lie case require $5u=0$ and $[u,v]\ne0$, and take the above Lie terms as the frame. All further constraints translating an integer Diophantine equation into its polynomial interpretation are positive existential formulas in equations. Introduce variables for intermediate products, distribute finite disjunctions, and existentially quantify the witnesses. The result is a finite list of systems, each consisting of equations and the same single inequation. Negating each such system gives one parameter-free quasiidentity. If the integer equation has no solution, each quasiidentity holds in all free algebras of the appropriate kind: a failure would force characteristic five, hence a sound arithmetic interpretation. If it has a solution, a pair of distinct native free generators in any such algebra of characteristic five and rank at least two gives a frame, and one of the systems has a solution there. Consequently an algorithm for the common quasiidentities would decide integer Diophantine solvability. This proves (e) and (f) of Theorem~\ref{th:224}.

\section[One relation in matrix and standard varieties (D2.25)]{One relation in matrix and standard varieties}\label{sec:d225}

Write \(k=\mathbb Q\). A variety of associative \(k\)-algebras is a
class defined by polynomial identities. If \(F_{\mathcal V}(X)\) is the
free algebra in the variety \(\mathcal V\) on a finite set \(X\), a
one-relator presentation in \(\mathcal V\) has the form
\(F_{\mathcal V}(X)/(f)\), where \((f)\) is the ordinary two-sided
ideal generated by the single element \(f\). Its word problem asks
whether two given rational noncommutative polynomials in \(X\)
represent the same element. Bokut' called \(\mathcal V\) \emph{Magnus}
if this problem is decidable in each such algebra. He asked this
question in 1982 for the full matrix varieties and for the standard
varieties \cite[Section~3(6),(7), p.~5 of the Russian edition]{b224Bokut}.

Let \(\mathcal M_n\) be the variety defined by the identities of
\(M_n(k)\), and let \(\mathcal S_n\) be the variety defined by
\[
 s_n(x_1,\ldots,x_n)=
 \sum_{\pi\in\mathfrak S_n}\operatorname{sgn}(\pi)
                  x_{\pi(1)}\cdots x_{\pi(n)}=0 .
\]
The subscript on \(\mathcal S_n\) is the degree of the identity.

\begin{theorem}\label{thm:d225}
There is an integer \(L\) such that \(\mathcal M_n\) is not Magnus
for every \(n\ge 4L\), and \(\mathcal S_n\) is not Magnus for every
\(n\ge 8L\). In each of these varieties a fixed one-relator algebra
has undecidable word problem. Both statements hold with or without
a distinguished identity element.
\end{theorem}

We construct a single relation that forces several equations in
distinct matrix positions. To separate the positions, the same relation
must first produce orthogonal idempotents. The following exponent
makes the relation explicit. We use \([u,v]=uv-vu\).

\begin{lemma}\label{lem:d225-power}
Let \(d\ge2\), and let \(t,h\) belong to a unital algebra over a
field of characteristic zero satisfying \(s_d=0\). If
\([h,t]=p(t)\) for a nonzero polynomial \(p\), then
\[
                         p(t)^{\,2d^3+4d^2}=0 .
\]
\end{lemma}

\begin{proof}
In this proof let \(k\) denote the given field. Work first with
operators on \(k(T)\): \(T\) denotes multiplication by the
indeterminate, \(\partial=d/dT\), \(q=p(T)\), and \(H=q\partial\).
Let \(D\) be the unital algebra generated by \(T,H\). The relation
\(HT=TH+q\) puts any word in the form \(\sum_j a_j(T)H^j\):
move \(H\) to the right, inducting first on the number of occurrences
of \(H\), then on the number of pairs in reverse order. These normal
forms are unique. Indeed the operators \(\partial^j\) are independent
over \(k(T)\): in an identically zero operator of highest order \(r\),
commuting on the right with \(T\) a total of \(r\) times gives \(r!\)
times its leading coefficient. The coefficient of \(\partial^j\)
in \(H^j\) is \(q^j\). Thus the displayed relation presents \(D\),
and \(T\mapsto t,\ H\mapsto h\) defines a homomorphism. Denote its
kernel by \(I\). Every evaluation of \(s_d\) on \(D\) lies in \(I\).

For \(0\le j\le d\), let \(\ell_j\) be the polynomial of degree at
most \(d\) that is \(1\) at \(j\) and \(0\) at the other integers
in \([0,d]\). Define
\[
 A_i=\frac{T^i\partial^{\,i+1}\ell_{i+1}(T\partial)}{(i+1)!}
               \quad (0\le i<d),\qquad
 W=s_d(A_0,\ldots,A_{d-1}).
\]
On the subspace with basis \(1,T,\ldots,T^d\), the operator
\(T\partial\) is diagonal with eigenvalues \(0,1,\ldots,d\).
Thus \(A_i\) acts as the matrix unit \(E_{i,i+1}\) in this basis.
Only the product in increasing order of \(i\) survives in \(W\);
it acts as \(E_{0,d}\). In particular \(W\ne0\). Put \(b=2d\) and
\(D_0=bd=2d^2\). Moving \(\partial\) past \(T\) by
\(\partial T=T\partial+1\) increases neither degree. Each \(A_i\)
has \(T\)-degree and \(\partial\)-degree at most \(b\). Hence
\[
 W=\sum_{j=0}^{r} a_j(T)\partial^j,\qquad a_r\ne0,\qquad
                    r\le D_0,\quad \deg a_r\le D_0 .
\]

Conjugation \(\sigma(u)=q^{-1}u q\) in the operators on \(k(T)\)
preserves \(D\) in both directions: it fixes \(T\) and sends \(H\)
to \(H+p'(T)\). The operators \(u_i=A_iq^b\) belong to \(D\) and
have \(H\)-degree at most \(b\). To check this, write
\(\partial=q^{-1}H\). Inductively \(\partial^j=q^{-j}P_j\)
with \(P_j\in D\) of \(H\)-degree at most \(j\), because
\(P_{j+1}=\sigma^{-1}(P_j)H\). For \(j\le b\) this gives
\(\partial^j q^b=q^{\,b-j}\sigma^b(P_j)\in D\).
For any integer \(m\) put
\[
       P(m)=s_d(u_0q^m,\ldots,u_{d-1}q^m)\,q^{-dm}.
\]
Moving all powers of \(q\) to the right gives an alternating sum of
products in which the \(j\)-th factor, numbering from \(j=0\), is
\(\sigma^{-jm}(u_{\pi(j)})\). Since \(\sigma^a(H)=H+a p'(T)\),
each such factor is a polynomial in \(m\) of degree at most \(b\)
with coefficients in \(D\). Thus \(P(m)\) is a \(D\)-valued
polynomial of degree at most \(D_0\).

Set \(M=dD_0\). For \(0\le m\le D_0\), all arguments of \(s_d\)
lie in \(D\). Right multiplication of its value by \(q^{M-dm}\)
gives \(P(m)q^M\in I\). Interpolation at these \(D_0+1\) distinct
points, now in the \(k\)-vector space \(D/I\), gives the same
inclusion at \(m=-b\). Since \(u_iq^{-b}=A_i\), this says
\(W q^{M+bd}\in I\). Right commutation with \(T\), \(r\) times,
gives \(r!a_r(T)q^{M+bd}\in I\). If \(a(T)q^v\in I\), then
\[
     [H,a(T)q^v]-v\,a(T)q^v p'(T)=a'(T)q^{v+1}\in I .
\]
Iterate \(\deg a_r\) times. The last derivative is a nonzero scalar,
so \(q^{M+bd+\deg a_r}\in I\). Multiplication by the remaining power
of \(q\) gives \(q^{M+bd+D_0}=q^{2d^3+4d^2}\in I\).
\end{proof}

\begin{lemma}\label{lem:d225-compress}
Let \(A=k\langle x_1,\ldots,x_m\rangle/(r_1,\ldots,r_R)\) be a
nonzero unital algebra given by a finite ordinary presentation over
\(k=\mathbb Q\), and \(L=\max\{3,R+2\}\). Suppose
\(M_L(A)\in\mathcal V\subseteq\mathcal S_d\), where \(d\) is even.
There is a one-relator algebra \(B\) in \(\mathcal V\) with an
effective embedding of \(A\) in a corner of \(B\).
\end{lemma}

\begin{proof}
Use sites \(0,\ldots,L-1\), with subscripts on sites read modulo \(L\).
Set \(\lambda_i=i+1\),
\(p(T)=T\prod_{i=0}^{L-1}(T-\lambda_i)\), and
\(K=2d^3+4d^2\). For each site define the polynomial
\[
 e_i(T)=g_i(T)^K v_i(T),\qquad g_i(T)=p(T)/(T-\lambda_i),
\]
where \(v_i\) is the inverse of \(g_i^K\) modulo
\((T-\lambda_i)^K\), represented by its remainder of degree \(<K\).
It exists since \(g_i(\lambda_i)\ne0\). Modulo the power belonging
to its own root \(e_i\) is \(1\), and modulo the \(K\)-th power
belonging to any other root, including \(0\), it is \(0\).
All \(e_i\) have zero constant term.

Use generators \(t,z_0,\ldots,z_{L-1},y_1,\ldots,y_m\). In the
following polynomials \(e_i\) stands for \(e_i(t)\):
\[
 c_i=e_i z_i e_{i+1},\qquad C_i=c_i c_{i+1}\cdots c_{i+L-1},
 \qquad P=C_0,\qquad X_j=P y_j P .
\]
For \(1\le a\le R\), let \(r'_a\) be \(r_a(X_1,\ldots,X_m)\)
with the constant term interpreted as that scalar times \(P\).
Take the following \(L+R\) polynomials:
\[
 \begin{aligned}
 H_{i,i+1}&=e_i(C_i-e_i)c_i e_{i+1} &&(0\le i<L),\\
 H_{0,a+1}&=e_0\,r'_a\,c_0\cdots c_a\,e_{a+1} &&(1\le a\le R).
 \end{aligned}
\]
Their ordered pairs of subscripts are distinct, since
\(2\le a+1\le L-1\), and no pair is diagonal. Let \(H\) be their
sum. In the relatively free algebra impose the one relation
\[
                           f=p(t)+[t,H]=0.                    \tag{*}\label{eq:d225-single}
\]
Every symbol in \eqref{eq:d225-single} other than the stated
generators is a polynomial abbreviation.

If \(B\) is nonunital, do the following calculation in its
unitization. This preserves \(s_d=0\) for even \(d\): expand by
multilinearity; terms with two identities as arguments vanish by
alternation, and those with one identity vanish because its \(d\)
insertion positions contribute alternating signs. Now
\([H,t]=p(t)\), so Lemma~\ref{lem:d225-power} gives \(p(t)^K=0\).
The congruences defining \(e_i\) and the Chinese remainder theorem
make the \(e_i(t)\) mutually orthogonal idempotents. Adjoin to this
family \(e_*=1-\sum_i e_i\), so it sums to \(1\). Each member
commutes with \(t\), and each \(H_{ij}\) lies in its indicated
off-diagonal block \(e_i B e_j\). Hence the diagonal blocks of
\([t,H]\) vanish. Taking the diagonal blocks of \eqref{eq:d225-single}
and summing yields \(p(t)=0\), since \(p(t)\) itself commutes with
the idempotents. The polynomial \((T-\lambda_i)e_i(T)\) is divisible
by \(p(T)\), so \(t e_i=\lambda_i e_i\). The \((i,j)\)-block of
\eqref{eq:d225-single} gives
\((\lambda_i-\lambda_j)H_{ij}=0\), whence all \(H_{ij}=0\).

It follows that \(C_i c_i=c_i\). Right multiplication by
\(c_{i+1}\cdots c_{i+L-1}\) gives \(C_i^2=C_i\), in particular
\(P^2=P\). Each \(X_j\) and \(r'_a\) now belongs to \(PBP\).
Right multiplication of \(H_{0,a+1}=0\) by
\(c_{a+1}\cdots c_{L-1}\) gives \(r'_aP=0\), hence \(r'_a=0\).
There is therefore a homomorphism \(A\to PBP\) taking \(1\) to
\(P\) and \(x_j\) to \(X_j\).

For injectivity evaluate in \(M_L(A)\). Take \(t\) diagonal with
entries \(\lambda_i1_A\), let \(z_i=E_{i,i+1}\) be the cyclic
matrix units, and put \(y_j=x_j E_{00}\). Then \(e_i=E_{ii}\),
\(c_i=E_{i,i+1}\), \(C_i=E_{ii}\), and \(X_j=x_j E_{00}\).
All \(H_{ij}\) vanish, as does \(p(t)\). Since this model belongs
to \(\mathcal V\), evaluation factors through \(B\).
The composite \(A\to PBP\to M_L(A)\) is \(a\mapsto aE_{00}\),
which is injective. Substitution of the displayed polynomials for
the generators and local identity is effective. In the nonunital
language every polynomial used to define \(f\), and the image \(P\)
of the source identity, has zero constant term. Finally \(f\)
itself is not an ambient identity: take \(t=\mu I_L\) in the same
model with \(p(\mu)\ne0\), and all other generators zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:d225}]
We use a fixed ordinary finitely presented algebra \(A\) over
\(\mathbb Q\) from Sapir's construction
\cite[Lemma~1(a) and Proposition~3]{D225Sapir1989}.
Here are the two properties needed. The algebra \(S_{n,m}\) on
p.~569 has a finite list of ordinary defining relations. The ideal
generated by its distinguished elements \(A,B,q_1,\ldots,q_n\)
has fourth power zero and commutative quotient. In the proof of
Proposition~3 (pp.~575--577) a fixed matrix of differential
operators determines two finitely generated ideals \(N_1,N_2\).
Sapir constructs words \(s_j\) for which membership in \(N_1+N_2\)
is equivalent to membership of \(j\) in a nonrecursive set. Thus
the single quotient \(S_{n,m}/(N_1+N_2)\) is ordinarily finitely
presented and has undecidable word problem; use it for \(A\),
adjoining an identity if necessary. Unitization of an ordinary
nonunital presentation means imposing the same constant-free
relators in the unital free algebra. The inherited commutator ideal
still has fourth power zero. In particular \(A\) satisfies
\[
                [u_1,u_2][u_3,u_4][u_5,u_6][u_7,u_8]=0 .
\]

By Mal'tsev's identity-basis theorem for upper triangular matrices
\cite[Theorem~1]{D225Maltsev1971}, the last identity generates
all identities of \(4\)-by-\(4\) upper triangular matrices in
characteristic zero. Consequently every identity of \(M_4(k)\)
holds in \(A\). Let \(R\) be the number of relators in the fixed
ordinary presentation of \(A\), and \(L=\max\{3,R+2\}\).
We have \(M_L(A)\in\mathcal M_{4L}\): each entry of an identity
of \(M_{4L}(k)=M_L(M_4(k))\), evaluated on \(L\)-by-\(L\)
matrices of distinct variables, is an identity of \(M_4(k)\),
and hence of \(A\). Also \(\mathcal M_{4L}\subseteq\mathcal M_n\)
for \(n\ge4L\): restrict each identity of \(M_n(k)\) to a
\(4L\)-square corner. Its scalar constant term is zero by
evaluation at zero, so restriction works in the unital language
as well.

By the Amitsur--Levitzki identity \cite{D225AmitsurLevitzki1950},
\(\mathcal M_n\subseteq\mathcal S_{2n}\).
Apply Lemma~\ref{lem:d225-compress} to \(\mathcal V=\mathcal M_n\)
with \(d=2n\), for each \(n\ge4L\).
For the second family, \(M_L(A)\) satisfies \(s_{8L}=0\).
Expanding the standard polynomial by its first position shows that
\(s_j=0\) implies \(s_{j+1}=0\). Hence \(M_L(A)\in\mathcal S_n\)
for \(n\ge8L\), and \(\mathcal S_n\subseteq\mathcal S_d\) for
the even integer \(d=2\lceil n/2\rceil\). Apply the same lemma
with \(\mathcal V=\mathcal S_n\). In both cases a word algorithm
for the fixed relative algebra \(B\) would decide the word problem
in \(A\) by replacing \(x_j\) with \(P y_j P\) and \(1\) with \(P\).
\end{proof}

\section[Quotients of nil algebras (D1.114(a))]{Quotients of nil algebras}
\label{sec:1114}

An associative algebra is \emph{nil} if each element is nilpotent.
It is \emph{locally nilpotent} if each finitely generated subalgebra is
nilpotent. Golod's finitely generated infinite-dimensional nil algebras
\cite{R1114Golod} distinguish the two conditions. In 1976 Ryabukhin constructed a countably generated locally
nilpotent algebra having every countably generated locally nilpotent algebra
over the same field as a quotient \cite[Corollary~1(a)]{R1114Ryabukhin}.
He also asked whether the class of nil algebras of countable dimension has
such a source. This question was recorded by 1982
\cite[p.~13, Problem~1.114(a); see also the preface]{dn}.
All homomorphisms in this section are algebra homomorphisms over the
stated field; algebras are taken without a specified identity.

\begin{theorem}\label{thm:1114}
Let $K$ be a countable field and $U$ an associative nil $K$-algebra of
at most countable dimension. There is a two-generated associative nil
$K$-algebra $B$ of countably infinite dimension which is not a quotient
of $U$.
\end{theorem}

The construction separates each possible pair of lifts in $U$ of the two
generators of $B$. We first show that finitely many power relations of
sufficiently large exponent leave a word whose powers can be distinguished
in finite-dimensional nilpotent algebras. In what follows, words have
positive length and $K\langle x,y\rangle_+$ denotes the free associative
$K$-algebra on $x,y$ without a unit.

\begin{lemma}\label{lem:1114flag}
Let $S$ be a multiplicatively closed set of nilpotent endomorphisms
of a $d$-dimensional vector space $V$ over a field. There is a complete
flag $0=V_0\subset V_1\subset\cdots\subset V_d=V$ with
$S V_j\subseteq V_{j-1}$ for $1\le j\le d$.
\end{lemma}
\begin{proof}
Induct on $d$. If all operators are zero, any complete flag suffices.
Otherwise choose $A\in S$ of least positive rank. Since $A$ is nilpotent,
$A$ cannot act surjectively on its nonzero image, so
$\operatorname{rank}(A^2)<\operatorname{rank}(A)$. Thus $A^2=0$.
If $P\in S$ and $APA\ne0$, minimality gives
$\operatorname{im}(APA)=\operatorname{im}(A)$. Then $AP$ would act
surjectively on $\operatorname{im}(A)$, contrary to the nilpotence of
$AP\in S$. It follows that
\[
 W=\operatorname{im}(A)+
       \sum_{P\in S}P\operatorname{im}(A)
 \quad\text{satisfies}\quad 0\ne W\subseteq\ker A\ne V .
\]
The space $W$ is $S$-invariant. The restrictions to $W$ and the induced
maps on $V/W$ are nilpotent and form multiplicatively closed sets.
Concatenate the flag in $W$ with the inverse images of the flag in $V/W$.
\end{proof}

\begin{lemma}\label{lem:1114power}
Let $p_1,\dots,p_r\in K\langle x,y\rangle_+$ and let $N_j\ge2$ be
integers with $\sum_{j=1}^r 1/N_j<1/2$. There exists a word $w$ with
the following property. For every integer $e\ge1$ there is a
finite-dimensional nilpotent $K$-algebra generated by a pair $X_e,Y_e$
such that
\[
 p_j(X_e,Y_e)^{N_j}=0\quad (1\le j\le r),\qquad
 w(X_e,Y_e)^e\ne0.
\]
\end{lemma}
\begin{proof}
Work first over the algebraic closure $k$ of $K$. Fix $d\ge2$ divisible
by all $N_j$. Write $M_d$ for the affine space of $d$ by $d$ matrices
over $k$. For each $N=N_j$ let $J_N$ be the nilpotent matrix with $d/N$
Jordan blocks of size $N$, and $O_N$ the closure of its conjugacy orbit in
$M_d$. An intertwiner between two such blocks defines a
$k[s]$-linear map $k[s]/(s^N)\longrightarrow k[s]/(s^N)$ and is
specified by the image of $1$. Consequently the centralizer has dimension
$(d/N)^2N=d^2/N$. Its group of invertible elements is a nonempty open
subset of the same dimension. The orbit map on $\mathrm{GL}_d$ has fibers
the cosets of this group, so the dimension formula for fibers gives
\[
 \dim O_N=d^2-d^2/N.
\]
The variety $O_N$ is irreducible and satisfies $Z^N=0$.
It contains $0$ because every nonzero scalar multiple of $J_N$ has the
same Jordan form as $J_N$.

Consider the pairs $(X,Y)\in M_d^2$ such that
$p_j(X,Y)\in O_{N_j}$ for every $j$. This closed set contains the
origin because all $p_j$ have zero constant term. Its graph in the
irreducible variety $M_d^2\times\prod_j O_{N_j}$ is cut out by the
$r d^2$ scalar equations $Z_j=p_j(X,Y)$. By Krull's height theorem,
each component has dimension at least
\[
 2d^2+\sum_j(d^2-d^2/N_j)-r d^2
   =\left(2-\sum_j 1/N_j\right)d^2 > 3d^2/2 .
\]
Here the dimension formula for affine varieties over $k$ identifies the
codimension of each component with the height of its prime ideal.
In particular this bound holds for a reduced irreducible component $C$
through the origin, using projection from the graph to $M_d^2$.

Let $T\subset M_d^2$ be defined by the vanishing of every word of length
$d$. A pair belongs to $T$ precisely when its two matrices strictly lower
a common complete flag: the forward implication follows by applying
Lemma~\ref{lem:1114flag} to all word evaluations (each is nilpotent),
and the reverse is immediate. Complete flags have dimension $h=d(d-1)/2$:
successively choosing lines in quotients contributes
$(d-1)+(d-2)+\cdots+1$ parameters. For each flag the space of
strictly lowering operators has dimension $h$, by writing its operators
in an adapted basis. The incidence of a flag and two lowering operators
therefore has dimension $3h$ and maps onto $T$. Thus
$\dim T\le 3d(d-1)/2 < \dim C$.

Let $R$ be the local ring of $C$ at the origin, $\mathfrak m$ its
maximal ideal, and $L$ its fraction field. The two coordinate matrices
$X,Y$ have entries in $\mathfrak m$. Since $C$ is not contained in $T$,
some word of length $d$ in these matrices is nonzero over $L$.
If all words were nilpotent over $L$, Lemma~\ref{lem:1114flag}
over that field would make every word of length $d$ vanish. Hence some
word $w$ is not nilpotent over $L$. Fix $e\ge1$. The matrix $w(X,Y)^e$
has a nonzero entry $z\in R$. Since $R$ is a Noetherian local domain,
$z\notin\mathfrak m^s$ for some $s$.

For completeness, if $z$ belonged to all these powers, form the Rees
algebra $H=\bigoplus_{n\ge0}\mathfrak m^nt^n\subset R[t]$. It is
Noetherian since $\mathfrak m$ is finitely generated and $H$ is generated
over $R$ by its degree-one part. Its graded ideal
$\bigoplus_{n\ge0}(zR\cap\mathfrak m^n)t^n$ has finitely many
homogeneous generators, of degrees at most $c$, say. In degree $c+1$,
their multiples have coefficients in $\mathfrak m zR$. But $zt^{c+1}$
would belong to the ideal; cancellation of $z\ne0$ would give
$1\in\mathfrak m$, a contradiction.

Reduce $X,Y$ modulo $\mathfrak m^s$ to obtain $X_e,Y_e$. All previous
power relations hold identically on $C$, so they hold after reduction;
the selected entry of $w(X_e,Y_e)^e$ survives. Every product of $s$
of the two matrices is zero because their entries come from
$\mathfrak m$. Their nonunital subalgebra over the original field $K$
is therefore nilpotent and is spanned over $K$ by the finitely many
words of lengths $1,\dots,s-1$. This also proves the assertion when
$K$ is finite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1114}]
Both $F=K\langle x,y\rangle_+$ and $U$ are countable as sets: an element
is a finite linear combination of elements of a countable basis with
coefficients in $K$. Enumerate all $p_i\in F$ and all
$(a_i,b_i)\in U^2$, repeating terms if necessary. We construct integers
$N_i$ inductively.

At stage $i$, suppose $N_j\ge 2^{j+2}$ has been chosen for $1\le j<i$.
Their reciprocal sum is at most $\sum_{j\ge1}2^{-j-2}=1/4$.
Apply Lemma~\ref{lem:1114power} to those earlier power relations, and
let $w_i$ be the word obtained. Since $U$ is nil, choose $e_i\ge i$
so that $w_i(a_i,b_i)^{e_i}=0$. The lemma supplies a finite-dimensional
nilpotent algebra $C_i$, generated by $X_i,Y_i$, on which all earlier
relations vanish but $w_i(X_i,Y_i)^{e_i}\ne0$. Write $s_i$ for an
integer such that every product of $s_i$ elements of $C_i$ vanishes.
Choose
\[
 N_i\ge\max\{2^{i+2},s_1,\ldots,s_i\}.
\]
Then $p_i^{N_i}$ vanishes on every marked pair $(X_j,Y_j)$ with $j\le i$.

Let $B$ be the quotient of $F$ by the two-sided ideal generated by all
$p_i^{N_i}$. Write $\bar x,\bar y$ for the images of its generators.
Every element of $B$ is represented by some $p_i$, hence nilpotent.
For fixed $j$, the defining relations with indices $i<j$ hold in $C_j$
by construction, and those with $i\ge j$ hold since $N_i\ge s_j$.
Thus evaluation descends to $B\twoheadrightarrow C_j$. In particular
\[
 w_j(\bar x,\bar y)^{e_j}\ne0\quad\text{in }B,\qquad
 w_j(a_j,b_j)^{e_j}=0\quad\text{in }U .
\]
A surjective algebra homomorphism from $U$ onto $B$ would give preimages of $\bar x,\bar y$; these equal
$(a_j,b_j)$ for some $j$, contradicting the displayed inequalities.

Finally, the nonzero products $w_j(\bar x,\bar y)^{e_j}$ have unbounded
length because $e_j\ge j$. If $B$ were finite-dimensional, the left
multiplications by its elements on its unitization $K\oplus B$ would form
a semigroup of nilpotent operators on a finite-dimensional space.
Lemma~\ref{lem:1114flag} would annihilate every product of
$1+\dim_K B$ such operators. Applying these products to the identity
would bound the lengths of nonzero words, a contradiction. The words in
two letters span $B$, so its dimension is countably infinite.
\end{proof}

\section[Periodic skew linear groups (D2.100)]{Periodic skew linear groups}\label{sec:skewperiodic}
A group is \emph{periodic} if each of its elements has finite order, and
\emph{locally finite} if each finitely generated subgroup is finite.
Schur's theorem gives local finiteness for periodic matrix groups over
commutative fields. For a division ring finite dimensional over its
center the same conclusion follows by restriction of scalars; it also
follows when each finite set of entries belongs to a division subring
finite dimensional over its center. Suprunenko asked whether this local finite-dimensionality hypothesis
can be removed, drawing particular attention to the modular case
\cite[Part II, no.~100, p.~40]{dn}. The question was recorded by 1982. The example
below is nonmodular.
\begin{theorem}\label{thm:skewperiodic}
For each prime \(p>2^{48}\) there exist a division ring \(D\) of
characteristic zero, an integer \(d\le p^2\), and an infinite
two-generated subgroup of \(\mathrm{GL}_{d}(D)\) of exponent \(p\).
\end{theorem}
Throughout this section, trace on matrices means the sum of the
diagonal traces, not their average. We first obtain the same
denominator bound for all the hyperbolic groups approximating the
Burnside group. A bound depending on the individual group would not
give a bound on \(d\).

\subsection{A uniform denominator for the Burnside approximants}
Let \(F=\langle a,b\rangle\) be free, \(N_0=1\), and \(G_i=F/N_i\).
Choose \(A_j\) of minimum word length among words whose images have
infinite order in \(G_{j-1}\), and put
\(N_i=\langle\!\langle A_1^p,\ldots,A_i^p\rangle\!\rangle_F\).
The graded Burnside presentation theorem states that every \(A_j\)
exists, each \(G_i\) is word hyperbolic, and \(F/\bigcup_iN_i\) is
the infinite free Burnside group \(B(2,p)\)
\cite[Theorem~1(a)--(c),(f)]{spIvanovICM}. For the same choice of
periods, Ivanov's almost-asphericity theorem
\cite[Theorem~6(a)]{spIvanovERA} gives the presentation of the
\(\mathbb ZG_i\)-module \(N_i/[N_i,N_i]\): its generators are the
classes of the \(A_j^p\) for \(j\le i\), and the relation for each
generator is annihilation by \(1-Q_j\), where \(Q_j\) is the primitive
root of \(A_j^p\) in \(F\). Here \(Q_j=A_j\). Indeed, \(A_j\) is
cyclically reduced by minimality, and if \(A_j=W^k\) with \(k>1\),
then \(W\) is shorter and already has infinite order in \(G_{j-1}\).
Thus if \(C_j=\langle A_jN_i\rangle\le G_i\),
\begin{equation}\label{eq:sprelmodule}
 N_i/[N_i,N_i]\ \cong\ \bigoplus_{j=1}^i \mathbb Z[G_i/C_j],
 \qquad [A_j^p]\longmapsto [C_j].
\end{equation}
The image of \(A_j\) has order \(p\): otherwise \(A_j\in N_i\),
and \([A_j^p]=p[A_j]\) contradicts the indivisibility of the indicated
basis element in the underlying abelian group.

Fix \(i\) and abbreviate \(G=G_i\). In its Cayley graph \(\Gamma\),
attach a disk for each left coset of each \(C_j\) along the translate
of the edge loop \(A_j^p\). More precisely the \(j\)-th family of
disks is \(G\times_{C_j}D^2\); the generator rotates the boundary
polygon through one of its \(p\) successive \(A_j\)-segments. This
rotation has the same effect on the boundary map as left multiplication
by \(A_jN_i\). The resulting \(G\)-space \(X\) has trivial cell
stabilizers except for the disk centers, after radial subdivision.
It has finitely many cell orbits. All the usual presentation loops
are killed: cyclic changes of the initial \(A_j\)-segment are
conjugate based loops, so the one disk per coset suffices. Thus
\(\pi_1(X)=1\). Since \(\Gamma\) is the cover of the two-petal rose
corresponding to \(N_i\), the connecting map
\[
 H_2(X,\Gamma;\mathbb Z)=\bigoplus_j\mathbb Z[G/C_j]
       \longrightarrow H_1(\Gamma;\mathbb Z)=N_i/[N_i,N_i]
\]
is the inverse of \eqref{eq:sprelmodule}. Hence \(X\) is acyclic,
and being a simply connected CW complex it is contractible.
For a finite subgroup of order divisible by a prime \(q\ne p\), an
order-\(q\) subgroup would have a fixed point by Smith's fixed point
theorem on the finite-dimensional mod-\(q\) acyclic complex \(X\).
This is incompatible with the list of stabilizers. Every finite
subgroup is therefore a \(p\)-group. For a nontrivial one, Smith's
theorem now says its fixed set is mod-\(p\) acyclic; this is a discrete
set of disk centers, hence a point. Infinite subgroups have empty
fixed sets. Thus \(X\) is a two-dimensional model for the classifying
space for proper \(G\)-actions. This construction is also the cyclic
isotropy model of \cite[Section~3.1]{spAntolinFlores}.

Let \(C_r^*(G)\) be the operator norm closure of the left convolution
action of \(\mathbb C[G]\) on \(\ell^2(G)\), and \(\tau\) its
identity-coefficient trace. Write \(Y=X/G\), let \(V\) be the set
of singular vertices in \(Y\), and take a free contractible
\(G\)-complex \(EG\). Set \(E=EG\times_G X\), and let \(W\) be the
inverse image of \(V\) under \(E\to Y\). Thus \(W\) is a disjoint
union of classifying spaces of cyclic groups of order \(p\);
in particular \(pH_1(W;\mathbb Z)=0\). The projection induces an
integral homology isomorphism of the pairs \((E,W)\to (Y,V)\):
filter by the skeleta of \(Y\) relative to \(V\); on each remaining
\(j\)-cell the map of relative pairs is
\((EG\times D^j,EG\times\partial D^j)\to(D^j,\partial D^j)\),
a homotopy equivalence. Excision and the exact sequences of
successive skeleta give the assertion. As \(V\) is discrete,
\(H_2(Y)\to H_2(Y,V)\) is an isomorphism (homology here and below is
integral). The boundary into \(H_1(W)\) then shows that
\begin{equation}\label{eq:sphomlift}
 p H_2(Y)\ \subseteq\ \operatorname{im}\bigl(H_2(E)\to H_2(Y)\bigr).
\end{equation}

We compute the part of degree-zero equivariant complex \(K\)-homology
detected by the two-cells. Write \(X^j\) for the \(j\)-skeleton. By
induction on cell orbits and Bott periodicity, a relative \(j\)-cell
with finite stabilizer \(H\) contributes its complex representation
ring \(R(H)\) in parity \(j\), and zero in the other parity.
Consequently
\[
 K_0^G(X,X^1)=C_2(Y),\quad K_1^G(X^1,X^0)=C_1(Y),\qquad
 K_0^G(X^1,X^0)=K_1^G(X^0)=0.
\]
The composite of the connecting map in the first pair and the
relative projection in the second pair is the ordinary cellular
boundary \(C_2(Y)\to C_1(Y)\), because the one- and two-cells are
free. Since \(K_1^G(X^1)\to K_1^G(X^1,X^0)\) is injective, exactness
gives an edge surjection
\[
 e:K_0^G(X)\to H_2(Y),
 \qquad \ker e=\operatorname{im}\bigl(K_0^G(X^0)\to K_0^G(X)\bigr).
\]
The reduced Baum--Connes assembly \(\mu:K_0^G(X)\to K_0(C_r^*(G))\)
is surjective for hyperbolic groups \cite[Theorem~20]{spMineyevYu}.
For an orbit of vertices of stabilizer \(H\), the trace on the
assembly of an irreducible \(H\)-representation \(U\) is
\(\dim_\mathbb C U/|H|\): its minimal projection in the \(U\)-block of
\(\mathbb C[H]\) has that normalized regular trace and restriction of
\(\tau\) to \(\mathbb C[H]\) is the same trace. This accounts for
\(\ker e\), with denominator dividing \(p\).

Given \(a\in K_0^G(X)\), choose by \eqref{eq:sphomlift} a class in
\(H_2(E)\) mapping to \(p e(a)\). It is represented by a map of
a finite disjoint union of closed oriented surfaces: pair oppositely
oriented edges of an integral singular two-cycle, and separate the
circles in each vertex link. Pull back \(EG\times X\to E\) to
these surfaces. Their free \(G\)-covers with the map to \(X\) define
a class \(b\in K_0^G(X)\) from their lifted spin\({}^c\) fundamental
classes. Its edge is \(pe(a)\): cellular approximation and restriction
of the fundamental class to each oriented two-cell give the local
Bott generator, so the top edge is the pushforward of the fundamental
two-cycle. By Atiyah's covering index theorem
\cite{spAtiyah}, \(\tau_*\mu(b)\) is the sum of the ordinary integer
indices of the surface operators. This uses free covers of compact
surfaces; no proper pushforward from a noncocompact universal free
space is needed. Since \(pa-b\in\ker e\), surjectivity of assembly
now gives, for every \(i\),
\begin{equation}\label{eq:sptrace}
 \tau_* K_0(C_r^*(G_i))\ \subseteq\ p^{-2}\mathbb Z .
\end{equation}

\subsection{From matrix rank to a projection trace}
For a finite matrix \(B\) over \(\mathbb C[G]\), define its von
Neumann rank as the trace of the projection onto \((\ker B)^\perp\)
in the input Hilbert space. We give the ambient-group case of the
rank-projection argument of Bunina, Miasnikov and Muliarchyk
\cite[Theorem~B]{spBMM}. The distinction is important: the projection
onto \((\ker B)^\perp\) itself need not belong to the reduced
\(C^*\)-algebra.

\begin{lemma}\label{lem:spproj}
For a finitely generated word-hyperbolic group \(G\), the von Neumann
rank of \(B\in M_{l,k}(\mathbb C[G])\) is the trace of a projection
in a finite matrix algebra over \(C_r^*(G)\).
\end{lemma}
\begin{proof}
Write \(|g|\) for word length in a fixed finite symmetric generating
set. We use the two metrics \(d_L(x,y)=|x^{-1}y|\) and
\(d_R(x,y)=|xy^{-1}|\). Each satisfies the Gromov product inequality
\((x|y)_o\ge\min\{(x|z)_o,(z|y)_o\}-\delta\), where
\((x|y)_o=(d(x,o)+d(y,o)-d(x,y))/2\). In a product with no
subscript we use \(d_R\) and \(o=1\).

\emph{Three geometric estimates.}
First, if \(b\) is supported on \(\{|g|=n\}\), then
\begin{equation}\label{eq:spsphere}
 \max\{\|b*v\|_2,\|v*b\|_2\}\le C(1+n)\|b\|_2\|v\|_2 ,
 \qquad (b*v)(w)=\sum_{u v'=w}b(u)v(v').
\end{equation}
To check the bound, fix the input and output lengths \(m=|v'|\),
\(l'=|w|\), and choose one geodesic spelling of each word.
Set \(h_0=\lfloor(n+l'-m)/2\rfloor\), \(q=n-h_0\).
Let \(x,y\) be the chosen length-\(h_0\) prefixes of \(u,w\), and
\(z\) the point at distance \(q\) from \(u\) on \(u\) times the
geodesic to \(v'\). In the left metric \(d_L(x,y)\le4\delta\) and
\(d_L(x,z)\le 2+4\delta\). Indeed,
\((u|w)_1\ge h_0\) and \((1|w)_u\ge q-1\); applying the product
inequality twice along \(x,u,w,y\) at \(1\), and along \(x,1,w,z\)
at \(u\), gives these bounds. Thus \(y=xh,z=xh'\) with \(h,h'\) in
one fixed finite ball. Write \(u=xt,w=yk'\). The length-\(q\) split of
\(v'\) is \((t^{-1}h')((h')^{-1}h k')\).
For fixed \(h,h'\), put \(|b(xt)|\) into the entry \((x,t)\) of a
matrix when the split \(xt\) is the chosen one, and put
\(|v(v')|\) into the entry \((t,k')\) of a second matrix when the
displayed split of \(v'\) is the chosen one; all other entries are
zero. The splits of \(u\) and \(v'\) are unique; the squared
Hilbert--Schmidt norms of these matrices are respectively
\(\|b\|_2^2\) and \(\|v|_{\{|g|=m\}}\|_2^2\). Each \(w\) gives a
different \((x,k')=(yh^{-1},k')\). Its sum of contributions is
bounded by the corresponding entry in the matrix product. The
Hilbert--Schmidt norm of a product is at most the product of the
two Hilbert--Schmidt norms. Sum over the boundedly many \(h,h'\).
For fixed \(l'-m\), distinct input shells have orthogonal output
shells; there are at most \(2n+1\) differences. This proves the
first convolution bound; inversion proves the second.

For an equivariant operator \(T\) on \(\ell^2(G)\) with coefficient
maps between separable label Hilbert spaces, let \(T_g\) be its block
at \((g,1)\). Its \((x,y)\)-block is \(T_{xy^{-1}}\).
Write \(\|\cdot\|_{\mathrm{HS}}\) for Hilbert--Schmidt norm and set
\(\|T\|_t^2=\sum_g e^{2t|g|}\|T_g\|_{\mathrm{HS}}^2\).
Taking the scalar majorant \(\|T_g\|_{\mathrm{HS}}\) in
\eqref{eq:spsphere} gives
\begin{equation}\label{eq:spweight}
 \|T\|_{\mathrm{op}}\le
 C\sum_{n\ge0}(1+n)\Big(\sum_{|g|=n}\|T_g\|_{\mathrm{HS}}^2\Big)^{1/2}
 \le C_t\|T\|_t,\qquad t>0.
\end{equation}
The norm of the tail after shell \(R\) is at most
\(C\|T\|_t(\sum_{n>R}(1+n)^2e^{-2tn})^{1/2}\).

Second, there are finitely many triples \((E_0,F_0,f)\) with
\(0\le f\le1\), \(f|_{E_0}=0\), \(f|_{F_0}=1\), whose
rectangles \(E_0\times F_0\) cover all ordered pairs \(x\ne y\)
with \((x|y)=0\). They may be chosen with the following properties:
\[
 |f(x)-f(y)|\le16e^{-\alpha(x|y)},\qquad
 G=Z_0\sqcup Z_1,\quad E_0\subseteq Z_0,\quad f|_{Z_0}=0 .
\]
There is a constant \(b_0\) such that
\((z|y)\le b_0\) when \(z\in Z_0, f(y)\ne0\), and
\((x|z)\le b_0\) when \(x\in E_0,z\in Z_1\).
The same assertions hold for \((F_0,E_0,1-f)\) with its own partition.
Indeed, choose \(\alpha>0\) so that \(e^{\alpha\delta}\le\sqrt2\).
For distinct points put \(r(x,y)=e^{-\alpha(x|y)}\), and \(r(x,x)=0\).
Then \(r(x,y)\le\sqrt2\max(r(x,z),r(z,y))\).
The infimum \(\sigma(x,y)\) of sums of \(r\) along finite chains
satisfies \(r/2\le\sigma\le r\): splitting a chain at the edge
crossing half its total length and applying the last inequality twice
proves the lower bound by induction on the number of edges.
This metric is totally bounded, since a point beyond radius \(n\)
is within \(\sigma\)-distance \(e^{-\alpha n}\) of its length-\(n\)
point along a right-metric geodesic. For every center of a finite
\(1/32\)-net let \(h\) be its \(\sigma\)-distance function, let
\(E_0=\{h\le1/32\}, F_0=\{h\ge1/4\}\), and let \(f\) rise linearly
from zero to one between \(h=1/16\) and \(h=1/8\), constant
elsewhere. A pair at product zero is at distance at least \(1/2\).
Use \(Z_0=\{h\le3/64\}\) in the forward direction, and
\(Z_0=\{h\ge3/16\}\) in the reverse direction. All required separated
pairs are at distance at least \(1/64\), giving
\(b_0=\lceil(\log64)/\alpha\rceil\).

Third, given \(g,m\), the number of pairs \(x,z\) with
\(xz^{-1}=g,\ |z|=m,\ (x|z)\le b_0\) is bounded by a constant
\(N_0\) independent of \(g,m\). In fact
\((g|z^{-1})=m-(x|z)\); any two possible \(z^{-1}\)'s have product
at least \(m-b_0-\delta\), hence are at distance at most
\(2b_0+2\delta\). Take for \(N_0\) the size of this ball.
Interchanging the two positions gives the same bound with \(|x|=m\).

\emph{An adjoint estimate.}
Put \(H=\ell^2(G)^k\), \(N=\ker B\), \(Q=\operatorname{proj}_{N^\perp}\),
and \(d_0=\tau(Q)\); assume \(d_0>0\). In addition to the input space
\(H\), use one full copy \(J=H\) as the label space of the output
\(\ell^2(G)\otimes J\). On \(H\) let \(D_t\) multiply position \(y\)
by \(e^{t|y|}\), where \(0<2t\le\alpha\); let \(c=\max(1,C_t^2)\).
For selfadjoint \(M:H\to J=H\) satisfying
\[
 M N=0,\qquad c\sum_{y,j}e^{2t|y|}\|M\delta_{j,y}\|^2\le1
\]
define \(T_M w(x)=M\rho_xw\), where
\(\rho_x\delta_{j,y}=\delta_{j,yx^{-1}}\). Its \(g\)-block has
columns \(M\delta_{j,g^{-1}}\). Thus \(c\|T_M\|_t^2\le1\) and
\(\|T_M\|_{\mathrm{op}}\le1\). Its kernel contains \(N\), which
is invariant under right translations. The permissible \(M\) form
a norm-compact set: truncating rows and columns to length at most
\(R\) gives a uniform error at most \(2e^{-tR}/\sqrt c\), using
selfadjointness for the row tail, and the constraints are norm
closed by finite partial sums. By the tail estimate in
\eqref{eq:spweight}, \(M\mapsto T_M\) is norm continuous. The
resulting set of Gram operators \(A=T_M^*T_M\) is compact and
convex. Indeed \((sM_1^2+(1-s)M_2^2)^{1/2}\), for \(0\le s\le1\),
has the required constraints and gives the convex combination of
the Grams by summing squared norms over all right translates.

For \(X_0=1-A\), minimize
\(\tau(\sum_{j=1}^{n}X_0^j/j)\) on that compact convex family
of complements. Differentiation towards \(1-A'\) for any other
Gram \(A'\) gives, by cyclicity of the finite trace,
\[
 \sum_{j=0}^{n-1}\tau(X_0^j A')\le
 \sum_{j=0}^{n-1}\tau(X_0^j A)=\tau(1-X_0^n)\le d_0 .
\]
Here \(0\le A\le Q\), and \(X_0\) acts as the identity on \(N\).
Since all the summands on the left are nonnegative, the closed sets
on which the left-hand inequality with bound \(d_0\) holds for
all \(A'\) are nonempty and nested in \(n\). Choose one \(X_0\)
in their intersection, and put \(T=T_M\) for its Gram \(A=1-X_0\).
For \(0\ne u\in N^\perp\cap\operatorname{dom} D_t\), use as test
operator the row \(w\mapsto(\langle\rho_xw,u\rangle)_x/
(\sqrt c\,\|D_tu\|)\). Its Gram is in the family: for its row \(L\)
at the identity take \(M=(L^*L)^{1/2}\).
Cyclicity between the input and row traces gives
\[
 \sum_{j=0}^{n-1}\langle X_0^ju,u\rangle\le d_0 c\|D_tu\|^2 .
\]
Indeed the identity-position matrix coefficient of the row operator
times \(X_0^j\) times its adjoint is the indicated inner product
divided by \(c\|D_tu\|^2\). The rectangular trace identity follows
by expanding at the identity, translating position \(g\) to \(1\),
and summing; Cauchy--Schwarz justifies the exchange for square
summable rows and columns.

Expand \((A+\varepsilon)^{-1}\) in powers of \(X_0/(1+\varepsilon)\).
The last inequality bounds its quadratic form at \(u\) by
\(d_0c\|D_tu\|^2\). Apply Cauchy--Schwarz with
\((A+\varepsilon)^{\pm1/2}\), then let \(\varepsilon\downarrow0\):
\[
 |\langle w,u\rangle|^2\le d_0c\|D_tu\|^2\,\|Tw\|^2 .
\]
Riesz representation on \(\overline{\operatorname{ran}T}\) gives
a unique vector there with \(T^*v=u\) and
\(\|v\|\le\sqrt{d_0c}\,\|D_tu\|\). Each \(B^*\delta_{j,x}\) is
finitely supported and belongs to \(N^\perp\); these vectors have
dense span in \(N^\perp\). Hence \(\ker T=N\).
If \(P\) projects onto \(\overline{\operatorname{ran}T}\), polar
decomposition gives \(\tau(P)=d_0\) for the canonical trace on the
output. Parseval applied to \(P^*P=P\) gives
\(\sum_g\|P_g\|_{\mathrm{HS}}^2=d_0\).
Uniqueness of the representing vector for \(u=T^*\xi\) gives
\begin{equation}\label{eq:spadj}
 \|P\xi\|^2\le d_0c\,\|D_tT^*\xi\|^2
 \quad(T^*\xi\in\operatorname{dom}D_t).
\end{equation}

\emph{Decay of the range projection.}
For \(s\ge0,L<\infty\) put \(w(m)=(1+\min(m,L))^s\), and let
\(W_0\) multiply position \(x\) by \(w(|x|)\). The weights are
nondecreasing and \(w(m+n)\le w(m)w(n)\). Write
\(Z^2=\sum_g w(|g|)^2\|P_g\|_{\mathrm{HS}}^2\).
For a triple from the second estimate above, let \(\chi_{E_0}\)
denote position cutoff and \(Q_m^j\) cutoff to \(Z_j\) at length \(m\).
Set \(D_{t,R}=D_t\chi_{\{|y|\le R\}}\) and
\(U_R=(fT-Tf)D_{t,R}\), where \(f\) multiplies positions in either
Hilbert space. From \(PT=T\) and \(\chi_{E_0}f=0\),
\[
 W_0\chi_{E_0}PfT D_{t,R}=W_0\chi_{E_0}(PU_R-U_R).
\]
Split the intermediate position in \(PU_R\). Below constants may
depend on the group and \(s,t\), but never on \(R,L\).

For \(z\in Z_0, |z|=m\), a nonzero block of \(U_R\) requires
\(f(y)\ne0\), so \(|y|\le|zy^{-1}|-m+2b_0\). The third geometric
estimate bounds its multiplicity for each \(zy^{-1}\). In addition,
for \(|z|=m\) the bound \(w(|x|)\le w(|xz^{-1}|)w(m)\) and right
sphere convolution in \eqref{eq:spsphere} give
\[
 \begin{aligned}\|Q_m^0U_R\|_{\mathrm{HS}}&\le
 \sqrt{N_0}e^{2tb_0-tm}\|T\|_t,\\
 \|W_0P Q_m^0\|_{\mathrm{op}}&\le C(1+m)w(m)Z .\end{aligned}
\]
For \(z\in Z_1,|z|=m,x\in E_0\), the second separation gives
\(|x|\le|xz^{-1}|-m+2b_0\). Summing over the bounded number of
pairs for each difference gives
\[
 \|W_0\chi_{E_0}P Q_m^1\|_{\mathrm{HS}}
 \le\sqrt{N_0}(1+2b_0)^s Z .
\]
For the other factor the angular Lipschitz bound and \(2t\le\alpha\)
give \(|f(z)-f(y)| e^{t|y|}\le16e^{-tm} e^{t|zy^{-1}|}\),
since \(|y|=|zy^{-1}|-m+2(z|y)\). Test the adjoint on a vector
supported on the \(m\)-sphere: the scalar norm of its output is
bounded by convolution of the reflected \(\ell^2\) function
\(g\mapsto e^{t|g|}\|T_g\|_{\mathrm{HS}}\) with the sphere-supported
scalar norm of the test vector, times \(16e^{-tm}\).
Thus \(\|Q_m^1 U_R\|_{\mathrm{op}}\le16 C(1+m)e^{-tm}\|T\|_t\).
The two product bounds are summable over \(m\), since
\(w(m)\le(1+m)^s\); the direct term \(W_0\chi_{E_0}U_R\) uses
\(E_0\subset Z_0\) and the first bound. We obtain
\[
 \|W_0\chi_{E_0}PfTD_{t,R}\|_{\mathrm{HS}}
       \le \|T\|_t(C_s+C'_s Z).
\]
Its squared left side is
\[\sum_{x\in E_0,j}w(|x|)^2\|D_{t,R}T^*fP\delta_{j,x}\|^2,\]
by expansion in the output basis.
Monotone convergence in \(R\) now puts each of the vectors
\(T^*fP\delta_{j,x}\) in \(\operatorname{dom}D_t\).
Apply \eqref{eq:spadj} to \(fP\delta_{j,x}\),
use \(c\|T\|_t^2\le1\), and sum:
\[
 \|W_0\chi_{E_0}PfP\|_{\mathrm{HS}}
 \le\sqrt{d_0}(C_s+C'_s Z).
\]

On \(E_0\times F_0\) use \(P=PfP+P(1-f)P\); for the second term
use the reversed triple and take adjoints. The minimum of the two end
weights is bounded by either end weight. Squaring and summing over
the finite cover gives a constant \(C''_s\) with
\begin{equation}\label{eq:spcut}
 \sum_{\substack{x\ne y\\ (x|y)=0}}\min(w(|x|),w(|y|))^2
       \|P_{xy^{-1}}\|_{\mathrm{HS}}^2
 \le C''_s d_0(C_s+C'_s Z)^2 .
\end{equation}
Set \(M_s=\sum_g(1+|g|)^{2s}\|P_g\|_{\mathrm{HS}}^2\).
If \(M_s<\infty\), then \(Z^2\le M_s\) independently of \(L\).
Let \(L\to\infty\) in \eqref{eq:spcut}. For an element \(g\) of
length \(n\ge6\), take the cuts \(g=uv\) of its chosen geodesic with
\(n/3\le |v|\le2n/3\). There are at least \(n/6\) of them. The ordered
pairs \((u,v^{-1})\) have Gromov product zero, common difference
\(g\), and both lengths at least \(n/3\). Distinct cuts yield
distinct pairs, and a pair determines \(g\). The estimate implies
\(M_{s+1/2}<\infty\). Since \(M_0=d_0\), four iterations give \(M_2<\infty\).
By \eqref{eq:spsphere} the sum of the operator norms of the
shell convolutions for \(P\) is bounded by
\(C(\sum_{n\ge0}(1+n)^{-2})^{1/2}M_2^{1/2}\).
Its norm limit has the prescribed matrix entries, hence equals \(P\).
Each shell is finite and its coefficients are Hilbert--Schmidt on
\(J\). It follows that \(P\in\mathcal K(J)\otimes C_r^*(G)\), where
\(\mathcal K(J)\) denotes the compact operators.

Let \(e\) be a sufficiently large finite coordinate cutoff on \(J\),
so that \(\|P-ePe\|<1/4\). The spectrum of \(ePe\) lies within
\(1/4\) of \(\{0,1\}\). By continuous functional calculus its upper
spectral projection \(R\), cut at \(1/2\), belongs to the finite
matrix corner, and \(\|R-P\|<1/2\). The polar isometry of \(RP\)
has initial and final projections \(P,R\), since \(PRP\) and \(RPR\)
are invertible on their respective ranges. Thus
\(\tau(R)=\tau(P)=d_0\).
\end{proof}

By Lemma~\ref{lem:spproj} and \eqref{eq:sptrace}, the rank of every
finite matrix over \(\mathbb C[G_i]\) belongs to \(p^{-2}\mathbb Z\).

\subsection{Bounded matrix degree and passage to the limit}
Let \(G\) be a group for which all such ranks lie in
\(N^{-1}\mathbb Z\), for one positive integer \(N\). Denote by
\(\mathcal U\) the ring of closed densely defined operators affiliated
to the group von Neumann algebra \(\mathcal N(G)\). We use its usual
algebra structure (take closures of sums and products), and the
corresponding matrix rings. For \(s=u|s|\) in polar decomposition,
its Moore--Penrose inverse \(s^\dagger\) is \(|s|^{-1}u^*\), the
reciprocal being taken on the support and zero on the kernel. Thus
\(ss^\dagger,s^\dagger s\) are the range and initial support projections
respectively, and \(ss^\dagger s=s\). The same formulas for a
rectangular matrix, viewed as an off-diagonal block of a square
matrix, identify its algebraic image and kernel on free right
\(\mathcal U\)-modules with projection summands. Their dimensions
are the unnormalized traces of the projections. Isomorphic summands
have equal trace: a rectangular isomorphism extended by zero has
polar isometry relating their support projections. Thus dimension is
additive on split exact sequences, and the image of a complex
group-ring matrix has dimension equal to its Hilbert space rank.

Let \(S\) be the smallest subring of \(\mathcal U\) containing
\(\mathbb C[G]\) and closed under adjoint and \(s\mapsto s^\dagger\).
For \(s\in S\), the graph \(w=sy\) over right \(\mathcal U\)-modules
can be described by a finite homogeneous linear system over
\(\mathbb C[G]\), allowing existential right-module variables.
Indeed adjoints may be moved to the inputs of an expression since
\((s^\dagger)^*=(s^*)^\dagger\). Group-ring coefficients give one
linear equation each; sum uses parallel graphs and addition of the
outputs, and product uses composition. For the inverse step use
\[
      s^*s w=s^*y,\qquad w=s^*z .
\]
The first equation has the solution \(s^\dagger y\) in
\(\operatorname{im}s^*\), since \(s^*ss^\dagger=s^*\).
Two solutions there differ by an element of
\(\operatorname{im}s^*\cap\ker(s^*s)=0\), by the initial support
projection. Conversely \(s^\dagger y\) has the required form
\(s^*z\) by that projection. Substituting previously constructed
graphs proves the assertion.

For a finite matrix over \(S\), apply these equations entry by
entry and add in each output coordinate. Projection of the solution
module of a group-ring system \(L v=0\) onto output coordinates
therefore has image equal to the image of the given matrix.
Let \(L'\) be obtained from \(L\) by adjoining the equations that
those coordinates are zero. Both kernels are projective summands;
the projected image is projective as the image of a projection
matrix for \(\ker L\) followed by a coordinate matrix. The resulting
short exact sequence splits. Subtraction of the two nullities gives
\[
 \dim_{\mathcal U}(\text{projected image})
     =\operatorname{rank}(L')-\operatorname{rank}(L)\ \in N^{-1}\mathbb Z .
\]
In particular a nonzero idempotent in \(S\) has image of dimension at
least \(1/N\). The ring \(S\) is von Neumann regular since
\(ss^\dagger s=s\). If an idempotent \(e\) generates a nonminimal
nonzero right ideal, choose \(s\ne0\) in a proper nonzero right
subideal. Put \(f=ss^\dagger\in eS\). Then \(ef=f,\ fS=sS\) and
\(feS=fS\) because \(fef=f\). Now \(fe\) and \(e-fe\) are nonzero
orthogonal idempotents with sum \(e\): \(efe=fe,\ fefe=fe\), and
\(fS\ne eS\). Repeatedly split, starting with \(e=1\). The summands
still give a direct decomposition over \(\mathcal U\); their
dimensions add to one, so there can be at most \(N\) of them.
This process ends with at most \(N\) simple right summands in \(S_S\).
By the Artin--Wedderburn theorem,
\[
 S\ \cong\ \prod_{j=1}^{t} M_{d_j}(D_j),
 \qquad \sum_{j=1}^t d_j\le N .
\]
Every \(D_j\) has characteristic zero since each nonzero integer is
already invertible in the central scalars. The inclusion of
\(\mathbb C[G]\) thus embeds \(G\) into the product of the
\(\mathrm{GL}_{d_j}(D_j)\).

\begin{proof}[Proof of Theorem~\ref{thm:skewperiodic}]
For \(G_i\) the last argument applies with \(N=p^2\).
The ordered tuples of block sizes, sorted by size, range over a finite
set. Pass to an infinite subsequence with tuple
\((d_1,\ldots,d_t)\) fixed and take a nonprincipal ultrafilter
on it. In position \(j\), the coefficient division rings have a
division-ring ultraproduct \(D_j^\infty\): invert nonzero entries on
the set of indices where they are nonzero. This gives characteristic
zero because every positive integer is invertible in every factor.
Taking the matrices of the two free generators entrywise sends
\(F\) into \(\prod_j\mathrm{GL}_{d_j}(D_j^\infty)\).
A word in \(\bigcup_iN_i\) vanishes eventually, hence in the product.
A word outside that union is nontrivial at every stage; the finitely
many sets of stages on which it is detected by the respective
factors cover the subsequence, so one such set belongs to the
ultrafilter. Thus \(B(2,p)\) embeds in the product. As this group is
infinite, its image in one factor is infinite. That image is
generated by two elements, satisfies \(x^p=1\), and has exponent
exactly \(p\) since \(p\) is prime.
\end{proof}

\section[D2.36: Stable finiteness of factors and unit-regularity]{Stable finiteness of factors and unit-regularity}
\label{sec:d236}

A unital ring $R$ is \emph{regular} if for every $a\in R$ there is a $b\in R$ such that $aba=a$. It is \emph{unit-regular} if one can always choose $b$ invertible. It is \emph{directly finite} if $xy=1$ implies $yx=1$, and \emph{stably finite} if every matrix ring $M_m(R)$, $m\geq1$, is directly finite.
Goodearl asked whether a regular ring is unit-regular if every homomorphic image is directly finite \cite[Part II, Problem 36, p.~34]{dn}. The question was in circulation by 1982. Goodearl's version of Bergman's example \cite[Example~5.10]{D236GoodearlBook} shows that direct finiteness of the ring alone does not suffice. Chuang and Lee \cite[pp.~18--19]{D236ChuangLee} constructed a non-unit-regular subdirect product of simple artinian rings, with a directly infinite homomorphic image. For semiartinian regular rings, Baccella and Spinosa proved that direct finiteness of all factors is sufficient \cite{D236BS}.

\begin{theorem}\label{thm:d236}
There is a unital regular $\mathbb F_2$-algebra $R$ with a unique nonzero proper two-sided ideal $I$ such that $R/I\cong\mathbb F_2(t)$, every homomorphic image of $R$ is stably finite, and $R$ is not unit-regular.
\end{theorem}

\paragraph{The index.}
For a vector space $W$ over a field $k$, let $E(W)=\operatorname{End}_k(W)$ and let $F(W)$ be its two-sided ideal of finite-rank maps. Call $a\in E(W)$ Fredholm if its kernel and cokernel have finite dimension; its index is
\[
\operatorname{ind}(a)=\dim_k\ker(a)-\dim_k(W/aW).
\]
The class of $a$ modulo $F(W)$ is invertible precisely when $a$ is Fredholm. Indeed, choose complements $W=\ker(a)\oplus U=aW\oplus Z$ and let $b$ be the inverse of $a|_U:U\to aW$ on $aW$, zero on $Z$. Then $aba=a$, and $1-ba$ and $1-ab$ are projections onto $\ker(a)$ and $Z$. Conversely, if $1-ba$ and $1-ab$ have finite rank, their images contain $\ker(a)$ and map onto $W/aW$, respectively. The same splitting yields an inner inverse $b$ for any $a$, without a finiteness hypothesis; if $a$ has finite rank then $b$ has finite rank.

For Fredholm maps $a,b$, write $C(a)=W/aW$. The sequence
\[
0\longrightarrow\ker b\longrightarrow\ker(ab)\xrightarrow{b}\ker a
 \longrightarrow C(b)\xrightarrow{a} C(ab)\longrightarrow C(a)\longrightarrow0
\]
is exact: the map from $\ker a$ is reduction modulo $bW$, and the last map is the natural quotient. In particular the kernel at $C(b)$ consists of the classes of $x$ with $ax\in abW$, equivalently $x\in bW+\ker a$. Taking alternating dimensions gives
$\operatorname{ind}(ab)=\operatorname{ind}(a)+\operatorname{ind}(b)$.
For $W'\subset W$ of finite codimension, restriction as a map $W'\to W$ gives the exact sequence
\[
0\to\ker(a|_{W'})\to\ker(a)\to W/W'\xrightarrow{a} W/aW'
 \to W/aW\to0.
\]
Consequently $\operatorname{ind}(a|_{W'})=\operatorname{ind}(a)-\dim(W/W')$. Two representatives $a,a'$ of the same invertible class agree on the finite-codimensional subspace $\ker(a-a')$ and hence have the same index. Thus the index depends only on that class. It is additive under direct sums, by direct sums of the kernel and cokernel spaces.

A Fredholm operator with a unit inner inverse has index zero. Indeed, if $u$ is invertible and $aua=a$, then $ua$ is idempotent, $\ker(ua)=\ker(a)$, and $u$ identifies $W/aW$ with $W/(ua)W$. For any idempotent $e$, projection along $eW$ identifies $W/eW$ with $\ker(e)$.

\paragraph{Two representations modulo finite rank.}
Set $k=\mathbb F_2$. Both $k[t]$ and $k(t)/k[t]$ have countably infinite $k$-dimension: they are countable sets, and the latter contains the independent classes of $t^{-j}$, $j\geq1$. Fix identifications of both with one space $V$. Let $T_-$ and $T_+$ on $V$ be the respective multiplication-by-$t$ operators. For $0\ne p\in k[t]$, multiplication by $p$ on $k[t]$ is injective, with cokernel of dimension $\deg p$. On $k(t)/k[t]$ it is onto, as $r/p$ gives a preimage of $r$; its kernel is $p^{-1}k[t]/k[t]\cong k[t]/pk[t]$. Hence sending $t$ to the class of $T_-$ or $T_+$ defines embeddings
\[
\iota_-,\iota_+:k(t)\longrightarrow E(V)/F(V).
\]
Indeed every nonzero polynomial has invertible image; these commuting images and their inverses are contained in a commutative subring, and the field maps are unital into a nonzero ring. For $f=p/q\in k(t)^\times$ put $d(f)=\deg p-\deg q$. Every lift of $\iota_-(f)$ has index $-d(f)$ and every lift of $\iota_+(f)$ has index $d(f)$, by additivity under composition and invariance under finite-rank perturbations.

\paragraph{Mixing the two coordinates.}
Write $V_n=V^{\oplus 3^n}$, $E_n=E(V_n)\times E(V_n)$ and $J_n=F(V_n)\times F(V_n)$ for $n\geq0$. Identify $V_{n+1}$ with $V_n^{\oplus3}$ and embed $E_n$ unitally into $E_{n+1}$ by
\[
\theta_n(A,B)=\bigl(\operatorname{diag}(A,A,B),\,
                          \operatorname{diag}(A,B,B)\bigr).
\]
The preimage of $J_{n+1}$ is $J_n$, since each component occurs as a diagonal block. Thus $\theta_n$ induces an embedding of the quotients. Write
$j_0(f)=(\iota_-(f),\iota_+(f))$ and let $j_n:k(t)\to E_n/J_n$ be its successive images under these embeddings. Let $R_n\subset E_n$ be the inverse image of $j_n(k(t))$. Its map to $k(t)$ with kernel $J_n$ will be called the symbol map. The unital inclusions $R_n\hookrightarrow R_{n+1}$ preserve symbols, so their union $R$ has a surjective symbol map to $k(t)$ with kernel $I=\bigcup_n J_n$.

Each $R_n$ is regular. If $a\in R_n$ has nonzero symbol $f$, choose an inner inverse $b$ in $E_n$ componentwise. In $E_n/J_n$, the equation $aba=a$ forces $b+J_n=j_n(f^{-1})$. Thus $b\in R_n$. For $a\in J_n$ use finite-rank inner inverses in both components. Regularity passes to the union.

For $a=(a_1,a_2)\in R_n$ of symbol $f\ne0$, the pair of indices is
\begin{equation}\label{eq:d236ind}
   \bigl(\operatorname{ind}(a_1),\operatorname{ind}(a_2)\bigr)
     =\bigl(-d(f),d(f)\bigr).
\end{equation}
Indeed it holds at stage zero; the transition sends an index pair $(u,v)$ to $(2u+v,u+2v)$ and fixes $(-d,d)$. At any stage every other lift of the same field element differs by finite-rank operators in both coordinates.

\paragraph{Ideals and matrix rings.}
The ring $F(W)$ of finite-rank operators on a nonzero vector space is simple as a possibly nonunital ring. Given $h\ne0$ in $F(W)$ choose $v$ with $hv\ne0$. For a rank-one operator $x\mapsto\lambda(x)w$, sandwich $h$ between $x\mapsto\lambda(x)v$ on the right and a rank-one map taking $hv$ to $w$ on the left. Every finite-rank operator is a sum of rank-one operators, by expansion in a basis of its image.

If a nonzero ideal of $I$ meets $J_n$ in an element having a nonzero coordinate, multiplication by finite-rank maps supported in that coordinate gives the whole corresponding coordinate ideal of $J_n$. Its image in $J_{n+1}$ contains an element with both coordinates nonzero. Applying the rank-one argument in each coordinate gives all of $J_{n+1}$, then all later $J_m$. Hence $I$ is simple. For every nonzero $a\in R_n$, multiplication on the right by a rank-one map in a coordinate where $a$ is nonzero gives a nonzero element in $aR\cap I$. Thus every nonzero two-sided ideal of $R$ contains $I$; since $R/I$ is a field, the ideals of $R$ are exactly $0,I,R$.

Suppose $X,Y\in M_m(R)$ satisfy $XY=1$, and choose a common stage $R_n$. The field symbol $G$ of $X$ lies in $\operatorname{GL}_m(k(t))$. Each coordinate of $X$ is a Fredholm operator on $V_n^{\oplus m}$: the matrix algebra of $F(V_n)$ consists precisely of the finite-rank operators there, since restriction and projection give the matrix entries and the number of entries is finite. The coordinate operators are invertible modulo that ideal because $G$ is invertible. Their index pair is
\[
 \bigl(-d(\det G),d(\det G)\bigr).
\]
To see this, factor $G$ over the field by Gaussian elimination into permutations, elementary transvections and invertible diagonal matrices. A transvection lifts to $1+AE_{ij}$, $i\ne j$, with inverse $1-AE_{ij}$, for any lift $A$ of its off-diagonal entry. Permutations also lift invertibly and have determinant of degree zero. A diagonal factor contributes the sum of the index pairs in \eqref{eq:d236ind}, giving the claimed pair for its determinant. Additivity of $d$ under products and invariance under finite-rank perturbations give the formula for $X$. Both coordinate operators of $X$ are surjective since $XY=1$. Their indices are therefore nonnegative; being opposite, both vanish. Both operators are bijective, so $YX=1$. This proves stable finiteness of $R$, and the remaining quotients are a field and the zero ring.

\paragraph{The obstruction.}
The element $a=(T_-,T_+)\in R_0$ has symbol $t$ and index pair $(-1,1)$ at every stage. If $aua=a$ for some unit $u\in R$, choose a common stage for $a,u,u^{-1}$. Both coordinates of $u$ are then invertible and give unit inner inverses to the coordinates of $a$. Both indices would be zero. This proves Theorem~\ref{thm:d236}. The same index computation shows directly that the unit $t\in R/I$ has no unit lift to $R$, illustrating the unit-lifting condition of \cite[Proposition~6.3]{D236AGOP}.

Finally, $R$ has no minimal nonzero right ideal. For a nonzero right ideal $L$, choose $0\ne x\in L\cap I$ as above. By regularity choose $b\in R$ with $xbx=x$. Then $e=xb$ is a nonzero idempotent of $L\cap I$. In a stage $J_n$ containing $e$, its image at stage $n+1$ has a component of rank at least two: each old component is repeated twice in one of the new components. Choose a rank-one projection onto a line in the image of that component, annihilating its kernel and a complementary subspace of its image; put zero in the other component. The resulting idempotent $f\in J_{n+1}$ satisfies $ef=fe=f\ne e$. Thus $0\ne fR\subsetneq eR\subseteq L$: if $e=fr$, then $fe=e$, contradicting $fe=f$. In particular $R$ has zero right socle and lies outside the semiartinian case.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}